\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,array}
\usepackage[margin=.94in,headheight=14pt,headsep=15pt,footskip=25pt]{geometry}
\usepackage{fancyhdr}
\usepackage[backref=section,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Explicit irrationality measures for zeta(2), zeta(3) and zeta(5)},pdfauthor={Morley Davidson},pdfsubject={Certified denominator thresholds and finite determinant estimates}}
\makeatletter
\newcounter{citationsite}
\NewCommandCopy{\originalcite}{\cite}
\RenewDocumentCommand{\cite}{o m}{%
  \leavevmode
  \begingroup
    \stepcounter{citationsite}%
    \edef\@currentHref{citationsite.\arabic{citationsite}}%
    \let\@currentlabel\@currentHref
    \Hy@raisedlink{\hypertarget{\@currentHref}{}}%
    \IfNoValueTF{#1}{\originalcite{#2}}{\originalcite[#1]{#2}}%
  \endgroup
}
\makeatother
\renewcommand*{\backrefalt}[4]{\ifnum#1>0\relax#2\fi}

\newcommand{\dd}{\,\mathrm d}

\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\tv}{\mathrm{TV}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\title{Explicit irrationality measures for\texorpdfstring{\\}{ }$\zeta(2)$, $\zeta(3)$ and $\zeta(5)$}
\author{Morley Davidson}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
We give explicit denominator thresholds for the irrationality measures
obtained from Euler and factorial-window determinants for
$\zeta(2)$, $\zeta(3)$ and $\zeta(5)$. In particular,
$|\zeta(s)-p/q|>q^{-M_s}$ for every integer $p$ and every integer
$q>3^{3^{K_s}}$, where
\[
\begin{array}{c|ccc}
s&2&3&5\\
M_s&4.532869957396294&4.610094828700&43.534659544768\\
K_s&5\cdot10^{19}&10^{55}&10^{62}.
\end{array}
\]
Eight further cutoff statements treat relaxed exponents and the earlier
cubic family. The proof replaces the asymptotic analytic and arithmetic
remainders by explicit bounds, treats exceptional primes uniformly, and
converts a certified disk estimate into an approximation inequality with
multiplicative constant one. The sharper cubic exponent is to appear in
the second version of the joint preprint of Davidson and Raja.
The threshold calculations use exact rational arithmetic and are supplied
with reproducible verification code.
\end{abstract}

\section{Introduction}
\label{sec:introduction}

The irrationality exponent of a real number describes the powers of the
denominator with which it can be approximated infinitely often by rational
numbers. An upper bound for that exponent gives an inequality for all
sufficiently large denominators. A numerical version requires an explicit
threshold. In this paper we evaluate such thresholds for the determinant
constructions for $\zeta(2)$, $\zeta(3)$ and $\zeta(5)$. For the exponents
$M$ specified below, we prove
\[
 \left|\zeta(s)-\frac pq\right|>q^{-M}
 \qquad(p\in\mathbb Z,\ q\in\mathbb Z,\ q>Q),
 \qquad s\in\{2,3,5\},
\]
with a stated integer $Q$. The multiplicative constant in every inequality
is one, and the fraction $p/q$ need not be reduced.

The underlying constructions are the Euler determinants of
\cite{z2}, the four-window Pearson determinants of Davidson and Raja
\cite{z3}, and the factorial-window determinants of \cite{z5}.
For $\zeta(3)$ we include both the family in the first version of the
joint paper and the sharper construction that will appear in its
forthcoming second version. The latter gives
$\mu(\zeta(3))<4.610094828700$. The numerical witnesses for this revision
are included in the accompanying source data and identified in
Appendix~\ref{app:reproduction}. We also evaluate thresholds at the full
printed exponents $4.532869957396294$ for $\zeta(2)$ and
$43.534659544768$ for $\zeta(5)$.

The determinant estimates involve two different scales. Their degrees
grow linearly with a stage parameter $N$, whereas the logarithms of their
analytic decay and arithmetic normalization have quadratic main terms.
The analytic bound holds on a disk whose radius is exponentially small
in $N$. We quantify the remainders in both estimates and choose an
admissible stage proportional to $\log q$. A value-or-derivative argument
then gives the required rational-approximation inequality. The derivative
case is essential when the rational approximant is itself a zero of the
integer polynomial; simplicity of the determinant zeros makes the first
derivative sufficient.

The arithmetic estimates account for small primes, local basis reserves,
integer-part changes, and the variation of the prime profiles on a
truncated interval. An explicit bound for the Chebyshev function due to
Broadbent, Kadiri, Lumley, Ng and Wilk \cite{pnt} controls the weighted
prime sums. The analytic estimates combine product bounds with
quantitative smoothing of the particle configurations. These arguments
preserve the certified quadratic rates while replacing their remainders
by evaluated expressions. Exact rational calculations check the remaining
inequalities. This is especially useful at the full printed exponents,
where the available positive margin is small.

Rhin and Viola proved that $7.398537$ is an effective irrationality
measure for $\zeta(2)$ in 1993 \cite[pp.~85--86]{rv}. Their later bounds
are $\mu(\zeta(2))<5.441243$ in 1996 \cite{rv96} and
$\mu(\zeta(3))<5.513891$ in 2001 \cite{rv01}; these are effective as
well. Effectivity means that a denominator threshold is computable for
each positive increase of the exponent. The cited papers do not display
evaluated numerical thresholds. Their stated bounds therefore do not
give the inequalities at the smaller quadratic and cubic exponents
considered here. Our comparison concerns both the exponents and the
evaluation of their finite constants.

Our main theorem contains eleven choices of exponent and determinant
family. Each cutoff has the form $Q=3^{3^K}$, with $K$ specified in the
theorem. All displayed target exponents are interpreted as exact rational
numbers. The proof retains their strictly positive margin and checks every
stage and conversion condition without constructing these large integers.

\begin{theorem}\label{thm:main}\label{thm:explicit-cutoffs}
\label{thm:z3-cutoffs}\label{thm:z5-cutoffs}
For every row of Table~\ref{tab:main}, every $p\in\Z$, and every
integer $q>3^{3^K}$, one has
\begin{equation}\label{eq:main-conclusion}
\left|\zeta(s)-\frac pq\right|>\frac1{q^M}.
\end{equation}
No coprimality condition is imposed on $p$ and $q$.
\end{theorem}

\begin{table}[ht]
\centering
\begin{tabular}{@{}clll@{}}
\toprule
$s$&Determinant family&Exponent $M$&Cutoff parameter $K$\\
\midrule
2&Euler&$4.533$&$5\cdot10^7$\\
2&Euler&$4.54$&$10^6$\\
2&Euler&$4.532869957396294$&$5\cdot10^{19}$\\
\addlinespace
3&Cubic I&$4.62$&$10^{30}$\\
3&Cubic I&$4.612066287644$&$10^{57}$\\
3&Cubic II&$4.612066287644$&$10^{32}$\\
3&Cubic II&$4.6101$&$10^{40}$\\
3&Cubic II&$4.610094828700$&$10^{55}$\\
\addlinespace
5&Quintic&$43.6$&$10^{32}$\\
5&Quintic&$43.54$&$10^{35}$\\
5&Quintic&$43.534659544768$&$10^{62}$\\
\bottomrule
\end{tabular}
\caption{Explicit inequalities for every integer denominator $q>3^{3^K}$.
Cubic I is the family in the first version of Davidson--Raja;
cubic II gives the sharper bound to appear in its second version.}
\label{tab:main}
\end{table}

The entries are terminating decimals and hence exact rational exponents.
For example, the first row asserts that
\[
q>3^{3^{50\,000\,000}}\quad\Longrightarrow\quad
\left|\zeta(2)-\frac pq\right|>q^{-4.533}.
\]
The thresholds are conservative: their construction gives simple
integer expressions while retaining the full printed exponents.
The distinction between a printed exponent and the limiting quotient
of the determinant estimates is recorded in Section~\ref{sec:evaluation}.

\section*{Acknowledgements}
I am grateful to Hugh Montgomery, whose course in transcendence theory at Michigan
sparked my lasting interest in the arithmetic of zeta values.

I used OpenAI's ChatGPT and Codex to explore determinant families, develop arguments,
write and check computational certificates, and assist in preparing the manuscript.

\section{Determinants and the passage to denominators}
\label{sec:determinants}

All logarithms are natural. Every finite decimal used as an input below
denotes an exact rational number. For a nonzero rational polynomial
$F\in\mathbb Q[X]$, its Gauss valuation is the minimum of the $p$-adic
valuations of its coefficients. There is a unique positive rational
$\alpha$ for which $\alpha F$ is a primitive integer polynomial, up to
the harmless sign of $F$. Thus
\[
\log\alpha=\sum_p\bigl(-v_p^{\rm G}(F)\bigr)\log p.
\]
Negative summands are retained when they give a divisibility gain.

\subsection{The Euler determinant}

Put $D_n(t)=\prod_{j=1}^n(t+j^2)$, $D_0=1$, and
$C_m(t)=\prod_{a=0}^{m-1}(t+a^2)$, with $C_0=1$.
Let $B_j$ be the Bernoulli numbers, with $B_1=-1/2$, and let
$A_i=\sum_{j=1}^i(-1)^{j-1}/j^2$.
The Euler moment functional is determined by
\begin{align*}
\mathcal J_X(t^k)&=(-1)^k(2^{2k+2}-1)B_{2k+2},\\
\mathcal J_X\bigl((t+i^2)^{-1}\bigr)
&=(-1)^{i+1}\frac{iX}{2}+(-1)^iiA_i+\frac1{2i}.
\end{align*}
Set
\[
(s_1,s_2,c,\delta)=\frac1{606433}(54562,289589,14010,514106).
\]
For $606433\mid N$, write $m_1=s_1N$, $m_2=s_2N$, $m_3=cN$,
$r=\delta N$, and $b_m(t)=(-1)^mC_m(t)/(2m)!$. The normalized
determinant of \cite[Section~2]{z2} is
\begin{equation}\label{eq:euler-determinant}
F_N(X)=\det\left[(N!)^2\mathcal J_X\left(
\frac{b_{m_1+j}(t)b_{m_2+k}(t)C_{m_3}(t)}{(2m_3)!D_N(t)}
\right)\right]_{0\le j,k<r}.
\end{equation}
Its polynomial and simple-pole arguments determine the functional on all
entries by partial fractions. Write $P_N=\alpha_NF_N$ for its primitive
integer normalization. The source degree and simple-zero results give
\[
F_N\ne0,\qquad \deg P_N\le\gamma N+1,\qquad
\gamma=316844/606433,
\]
and every zero of $P_N$ is simple.

For the analytic estimates put
\begin{align*}
I_s(x)&=\int_0^s\log(x+u^2)\dd u,\\
Q(x)&=\pi\sqrt x+I_1(x)-I_{s_1}(x)-I_{s_2}(x)-I_c(x),\\
L(y)&=\sum_{s\in\{s_1,s_2,c\}}\int_0^s\log|y^2-u^2|\dd u
                         -\int_0^1\log|y^2-u^2|\dd u,\\
K_0&=2\delta+
\sum_{s\in\{s_1,s_2\}}\left[(s+\delta)^2\left(\log(2s+2\delta)-\tfrac32\right)
              -s^2\left(\log(2s)-\tfrac32\right)\right]
       +2\delta c(\log(2c)-1).
\end{align*}
At $X=\zeta(2)$ the positive moment density in the variable $x$ is
$\rho_E(x)=\pi x^2\cosh(\pi x)/\sinh^2(\pi x)$.

\subsection{The cubic and quintic determinants}

Write $H_i^{(s)}=\sum_{j=1}^i j^{-s}$ and $H_0^{(s)}=0$.
The two odd moment functionals are specified by
\begin{align*}
\mathcal F_{3,X}(t^k)&=(-1)^k\frac{2k+3}{2}B_{2k+2},\\
\mathcal F_{3,X}\bigl((t+i^2)^{-1}\bigr)
 &=i^2(X-H_{i-1}^{(3)})-\frac1{2i}-\frac12,\\
\mathcal F_{5,X}(t^k)&=(-1)^k\frac{(2k+3)(2k+4)(2k+5)}{24}B_{2k+2},\\
\mathcal F_{5,X}\bigl((t+i^2)^{-1}\bigr)
 &=i^4(X-H_i^{(5)})-\frac14+\frac1{2i}.
\end{align*}
For positive integers $m_i=s_iN$ and $h=\delta N$, set
\begin{align}
R_N(t)&=\frac{\prod_iD_{m_i}(t)}{D_N(t)},\notag\\
S_N&=\frac{(N!)^{2h}4^{h-1}}
 {\prod_i(m_i!)^{2h}\prod_{j=1}^{h-1}((2j)!)^2},\notag\\
F_N(X)&=S_N\det[\mathcal F_{s,X}(t^{j+k}R_N(t))]_{0\le j,k<h}.
\label{eq:odd-determinant}
\end{align}
The parameter tuples are
\begin{align*}
\text{cubic I:}\quad &(s_1,s_2,s_3,s_4;\delta)
                 =(322,1242,1587,6186;12132)/12800,\\
\text{cubic II:}\quad &(s_1,s_2,s_3,s_4;\delta)
                 =(321,1243,1588,6183;12139)/12800,\\
\text{quintic:}\quad &(s_1,s_2,s_3,s_4,s_5,s_6;\delta)
                 =(451,836,1194,1480,1677,2211;12048)/12800.
\end{align*}
The simple-zero argument of Davidson--Raja \cite{z3} applies to both
cubic tuples. The quintic counterpart is proved in \cite{z5}.
In each case $F_N\ne0$ and $P_N=\alpha_NF_N$ has only simple zeros,
with $\deg P_N\le\gamma N$, where $\gamma=1-\max_i s_i$.

The cubic densities are
$\rho_3(x)=4\pi^2x^3\sum_{a\ge1}a^2e^{-2\pi ax}$;
the quintic density is given in Section~\ref{sec:z5-analytic}.
The common external fields and scalar leading term are
\begin{align*}
L(z)&=\sum_i\int_0^{s_i}\log|z+u^2|\dd u
                    -\int_0^1\log|z+u^2|\dd u,\\
V(x)&=2\pi\sqrt x-L(x),\\
C^*&=-2\delta+2\delta\sum_i s_i(1-\log s_i)
                       +3\delta^2-2\delta^2\log(2\delta).
\end{align*}

\subsection{Certified numerical inputs}
\label{subsec:inputs}

The parameters used in the proof are collected in Tables~\ref{tab:inputs}
and~\ref{tab:decay}. Here $A$ is the disk exponent, $B$ is a lower
bound for the complete analytic decay, $\Lambda$ is an upper bound
for the arithmetic cost, and $g\le B-\Lambda$.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}llll@{}}
\toprule
Family&$\gamma$&$A$&$C_{\rm an}$\\
\midrule
Euler&$316844/606433$&$4.323101644480035032$&$10^{20}$\\
Cubic I&$3307/6400$&$6.63767067980409387$&$10^{20}$\\
Cubic II&$6617/12800$&$6.624941225744029218$&$10^{100}$\\
Quintic&$10589/12800$&$7.57087693123$&$10^{12}$\\
\bottomrule
\end{tabular}
\caption{Degree, disk and analytic-remainder parameters.}
\label{tab:inputs}
\end{table}

\begin{table}[ht]
\centering\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}llll@{}}
\toprule
Family&$B$&$\Lambda$&$g$\\
\midrule
Euler&$2.6939650213851576358833$&$2.1956719502813570015031$&$0.49829307110380063438$\\
Cubic I&$1.65402067219680102$&$0.91036074133917109$&$0.74365993085762993$\\
Cubic II&$1.655143326497330304$&$0.912255338972758773$&$0.742887987524571531$\\
Quintic&$1.1779163693750796290$&$1.0340510836049793054$&$0.1438652857701003236$\\
\bottomrule
\end{tabular}
\caption{Conservative rational decay and arithmetic endpoints.}
\label{tab:decay}
\end{table}

For the Euler family $B=D$. For the odd families write $B=D_{\rm r}-E$
in the cubic cases and $B=D-E$ in the quintic case, with
\[
\begin{array}{c|cc}
&D_{\rm r}\text{ or }D&E\\
\hline
\text{cubic I}&1.71376719221974150&0.05974652002294048\\
\text{cubic II}&1.716221411165851617&0.061078084668521313\\
\text{quintic}&1.1799163877354546290&0.002000018360375.
\end{array}
\]
The quintic certificate has the stronger exact lower endpoint
\begin{equation}\label{eq:z5-parameters}
D_J=93482607320748332048079706504/2^{96}>D.
\end{equation}
The source comparison inequalities, local valuation formulas and directed
numerical enclosures are supplied by \cite{z2,z5,z3}; the precise
source versions and verification records are specified in
Appendix~\ref{sec:reproducibility}.
For cubic II we use the completed certificate data for the forthcoming
second version of the joint paper, identified in the same appendix.

The admissible stages are the positive multiples of $606433$ for Euler,
the positive multiples of $12800$ for cubic I and quintic, and
\begin{equation}\label{eq:admissible-cubic-two}
N\equiv12800\pmod{10^{12}},\qquad N\ge10^{20},
\end{equation}
for cubic II. The last progression controls the distances of the omitted
poles from a moving contour endpoint. Arithmetic estimates apply to every
multiple of $12800$; the restriction \eqref{eq:admissible-cubic-two}
enters the analytic argument.

\subsection{A disk estimate and its denominator threshold}

The analytic and arithmetic estimates will give, for an explicitly
chosen $N_*(\eta)$,
\begin{equation}\label{eq:disk}
\sup_{|z-\zeta(s)|\le e^{-AN}}|P_N(z)|
 \le e^{-(g-\eta)N^2}
\end{equation}
at every admissible $N\ge N_*(\eta)$.
The following lemma includes an arbitrary residue class of stages.

\begin{lemma}[From stages to denominators]\label{lemma:transfer}
Suppose that $P_N\in\Z[X]\setminus\{0\}$ has only simple zeros,
$\deg P_N\le\gamma N+1$, and satisfies \eqref{eq:disk} with $\zeta(s)$
replaced by a real number $\xi$, for all $N\ge N_*$ in a fixed residue
class modulo $m$. Let
\[
M>\frac{\gamma A}{g},\qquad
0<\eta<g-\frac{\gamma A}{M},\qquad d=g-\eta,
\qquad \frac\gamma d<t<\frac M A.
\]
Then $|\xi-p/q|>q^{-M}$ whenever $p\in\Z$, $q\in\Z_{>0}$, and
\begin{equation}\label{eq:threshold}
\log q>\max\left\{
\frac{N_*}{t},\quad\frac{Am+1}{M-At},\quad
\frac{A+1/t+1}{dt-\gamma}\right\}.
\end{equation}
\end{lemma}

\begin{proof}
Choose the first allowed $N\ge t\log q$. Then $N<t\log q+m$.
If $|\xi-p/q|\le q^{-M}$, the second term of
\eqref{eq:threshold} gives $M\log q-AN>1>\log2$.
Thus $p/q$ lies in the concentric disk of half the radius in
\eqref{eq:disk}. One of $P_N(p/q)$ and $P_N'(p/q)$ is nonzero.
Integrality, the degree bound and Cauchy's derivative estimate give
\[
q^{-\gamma N-1}\le 2\exp(AN-dN^2).
\]
Since $\log q\le N/t$, this implies
\[
(d-\gamma/t)N^2\le(A+1/t)N+\log2.
\]
The third term in \eqref{eq:threshold}, together with
$N\ge t\log q$ and $N\ge1$, makes the left side greater than
$(A+1/t+1)N$. This is a contradiction.
\end{proof}

\section{Finite analytic estimates}\label{sec:analytic}

We prove, for the four families, the estimate
\begin{equation}\label{eq:analytic-summary}
\log\sup_{|z-\zeta(s)|\le e^{-AN}}|F_N(z)|
\le -BN^2+C_{\rm an}N\log(eN),
\end{equation}
with the rational inputs in Tables~\ref{tab:inputs} and~\ref{tab:decay}.
The continuum comparison measures and contact inequalities are those
of the cited constructions. We give the finite error estimates explicitly.

\subsection{Logarithmic energy and finite configurations}

We use the logarithmic potential and energy
\[
 U_\nu(z)=\int\log|z-w|\,\mathrm d\nu(w),\qquad
 I(\nu,\mu)=\iint\log|z-w|\,\mathrm d\nu(z)\,\mathrm d\mu(w),
 \qquad I(\nu)=I(\nu,\nu).
\]
The following estimate controls a finite configuration directly. Its
signed form will be used for the omitted-pole cubic determinant.

\begin{lemma}[Finite logarithmic energy]\label{lemma:finite-energy}
Let $\nu$ be a compactly supported real signed measure of mass $\delta$.
Suppose that, for some $C>0$ and $0<\alpha\le1$,
\[
 |\nu|(B(z,t))\le Ct^\alpha
 \qquad(z\in\mathbb C,\ 0<t\le1).
\]
Let $\varepsilon_i\in\{-1,1\}$ and $z_i\in\mathbb C$, $1\le i\le n$,
with $N^{-1}\sum_i\varepsilon_i=\delta$, and put $\vartheta=n/N$.
Fix $0<r<1$. If $\varepsilon_i\varepsilon_j=-1$, assume
$|z_i-z_j|>2r$. Write $\omega_{z,r}$ for uniform probability measure
on the circle with centre $z$ and radius $r$, and set
\[
 \sigma_r=N^{-1}\sum_i\varepsilon_i\omega_{z_i,r}.
\]
For every real field $Q$ defined at the centres,
\begin{align}
 &\frac1{N^2}\sum_{i\ne j}\varepsilon_i\varepsilon_j\log|z_i-z_j|
       -\frac1N\sum_i\varepsilon_iQ(z_i)\notag\\
 &\quad\le
 \frac1N\sum_i\varepsilon_i\bigl(2U_\nu(z_i)-Q(z_i)\bigr)-I(\nu)\notag\\
 &\qquad+\frac{\vartheta\log(1/r)}N
 +\frac{2\vartheta C}{\alpha}r^\alpha
 +I(\sigma_r-\nu).
 \label{eq:circle}
\end{align}
The last term is nonpositive. For positive configurations the separation
condition is vacuous and $\vartheta=\delta$.
\end{lemma}

\begin{proof}
The circular mean of $\log|z-w|$ about a centre $z_i$ is
$\log\max(r,|z_i-w|)$. Averaging both variables increases every
same-sign interaction. For opposite signs the separation hypothesis and
the mean-value property leave the interaction unchanged. Each circle
has self-energy $\log r$. Hence
\[
 \frac1{N^2}\sum_{i\ne j}\varepsilon_i\varepsilon_j\log|z_i-z_j|
 \le I(\sigma_r)+\frac{\vartheta\log(1/r)}N.
\]
The regularity hypothesis bounds the change of potential at each centre
by
\[
 \left|\int U_\nu\,\mathrm d\omega_{z_i,r}-U_\nu(z_i)\right|
 \le\int_0^r\frac{|\nu|(B(z_i,t))}{t}\,\mathrm dt
 \le\frac C\alpha r^\alpha.
\]
Expand
\[
 I(\sigma_r)=-I(\nu)+2I(\sigma_r,\nu)+I(\sigma_r-\nu)
\]
and sum the potential errors with their absolute signs to obtain
\eqref{eq:circle}. All displayed energies are finite by
the ball bound and the finite circle energies. For the zero-mass
measure $\kappa=\sigma_r-\nu$, regularization and integration by parts give
\[
 I(\kappa)=-\frac1{2\pi}\int_{\mathbb R^2}|\nabla U_\kappa|^2
 \,\mathrm dA\le0.
\]
The zero mass removes the boundary term at infinity, and finite energy
permits passage from smooth measures to $\kappa$.
\end{proof}

Taking $r=N^{-1/\alpha}$ makes the two explicit errors in
\eqref{eq:circle}, after multiplication by $N^2$, equal to
at most
\[
 \frac{\vartheta}{\alpha}(\log N+2C)N.
\]
The Euler family takes $\alpha=1/2$ and $\vartheta\le1$; the ordinary
cubic and quintic families take $\alpha=1/3$ and $\vartheta\le1$;
the omitted-pole family takes $\alpha=1/3$ and $\vartheta\le4$.

\begin{lemma}[Dirichlet test under circle averaging]
\label{lemma:dirichlet-test}
In the setting of Lemma~\ref{lemma:finite-energy}, put
$\sigma=N^{-1}\sum_i\varepsilon_i\delta_{z_i}$.
Let $f$ be a real Lipschitz function in $H^1(\mathbb R^2)$, with
Lipschitz constant $L$, and suppose, for $G>0$, that
\[
 \int f\,\mathrm d(\sigma-\nu)\le-a<0,
 \qquad
 \frac1{2\pi}\int|\nabla f|^2\,\mathrm dA\le G.
\]
Then
\[
 I(\sigma_r-\nu)
 \le-\frac{(a-\vartheta Lr)_+^2}{G}.
\]
In particular, if $d\le a^2/G$, then
\[
 I(\sigma_r-\nu)\le-d+\frac{2a\vartheta Lr}{G}.
\]
\end{lemma}

\begin{proof}
Circle averaging changes the pairing with $f$ by at most
$\vartheta Lr$. The Dirichlet identity and Cauchy--Schwarz yield
\[
 \left|\int f\,\mathrm d\kappa\right|^2
 \le G\bigl(-I(\kappa)\bigr),\qquad\kappa=\sigma_r-\nu.
\]
Apply this to the negative pairing and use
$(a-b)_+^2\ge a^2-2ab$.
\end{proof}

We also record the elementary tail reservation used in every family.
If $S(x)\le0$ and $S(x)+\sqrt x\le K$ on the physical ray, then, for
$N\ge1$,
\begin{equation}\label{eq:reference-tail}
 S(x)+\frac{\sqrt x}{N}
 =\left(1-\frac1N\right)S(x)+\frac{S(x)+\sqrt x}{N}
 \le\frac KN.
\end{equation}
Thus reserving $e^{-\sqrt x}$ in the reference measure costs at most
$KN$ when there are at most $N$ physical variables. The family proofs
give the numerical values of $K$.

For the ordinary positive-contour constructions, namely cubic I and
quintic, the certified comparison measure has mass $\delta$ and satisfies
\begin{equation}\label{eq:ordinary-contact}
\begin{aligned}
2U_\nu(x)-V(x)&\le c &&(x\ge0),\\
2U_\nu(z)+L(z)-A&\le c &&(z\in\Gamma).
\end{aligned}
\end{equation}
These are the mixed contact inequalities in
\cite[Section~4]{z3} and \cite[Section~7]{z5}.
Take the field to be $V$ on the ray and $A-L$ on the contour.
Lemma~\ref{lemma:finite-energy}, with all particle signs positive,
then bounds the leading configuration energy by $\delta c-I(\nu)$.
The following family estimates pay explicitly for the remaining factors.

\subsection{Logarithmic products and factorial normalization}

\begin{lemma}[Logarithmic mesh estimates]\label{lemma:logarithmic-mesh}
Let $N\ge1$ and $0\le m\le N$ be integers. For $x\ge0$,
\[
 0\le\sum_{j=1}^{m}\log(x+(j/N)^2)
       -N\int_0^{m/N}\log(x+u^2)\,\mathrm du
 \le2\log N+2.
\]
If $|w|\le2$ and $|j/N-w|\ge c/N$ at the mesh points of an interval
with mesh endpoints in $[0,1]$, where $0<c\le1$, then its right sum
satisfies
\[
 \left|\sum_j\log|j/N-w|-N\int\log|u-w|\,\mathrm du\right|
 \le2\log(6N/c)+c.
\]
\end{lemma}

\begin{proof}
For the first assertion, monotonicity bounds the error by
\[
 \log(x+1)-\int_0^1\log(x+u^2/N^2)\,\mathrm du
 \le\log\frac{x+1}{x+N^{-2}}+2\le2\log N+2,
\]
using $x+u^2/N^2\ge u^2(x+N^{-2})$.
For the second assertion, clip $\log|u-w|$ below at
$\log r$, $r=c/(2N)$. Mesh values are unchanged. The clipped function
has at most two monotonicity intervals and variation at most
$2\log(3/r)$. Its integral changes by at most
\[
 \int_{|u-\Re w|<r}\log\frac r{|u-\Re w|}\,\mathrm du\le2r.
\]
The bounded-variation Riemann-sum estimate proves the claim.
\end{proof}

\begin{lemma}[Odd-family normalization]\label{lemma:odd-normalization}
Let $h=\delta N$ and $m_i=s_iN$ be integers, with $0<\delta<1$ and
$0\le s_i\le1$. Put $k=\sum_i m_i$ and
\begin{align*}
 B_N={}&2h\log(N!)-2h\sum_i\log(m_i!)
       -2\sum_{j=1}^{h-1}\log((2j)!)+(h-1)\log4\\
      &+[2h(k-N)+2h(h-1)]\log N,\\
 C_*={}&-2\delta+2\delta\sum_i s_i(1-\log s_i)
                    +3\delta^2-2\delta^2\log(2\delta),
\end{align*}
where $0\log0=0$. Then
\[
 B_N\le C_*N^2+(2\log N+16)N.
\]
\end{lemma}

\begin{proof}
For $f(n)=n\log n-n$, $f(0)=0$, integral comparison gives
$0\le\log(n!)-f(n)\le1+\log n$ for $n\ge1$.
Only the $N!$ errors have a positive sign, and they contribute at most
$(2\log N+2)N$. Write
\[
 f(2j)=2j\log N+N g(j/N),\qquad
 g(x)=2x(\log(2x)-1),\quad g(0)=0.
\]
The powers of $\log N$ cancel exactly. On $[0,1]$, $g$ decreases to
$-1$ at $1/2$ and then increases to $2\log2-2<0$, so its variation is
less than two. Its Riemann-sum error contributes at most $4N$, and
$(h-1)\log4<2N$. The integral of $g$ gives the displayed $C_*$.
These payments are smaller than the stated remainder.
\end{proof}

\subsection{The Euler family}
\label{sec:explicit-analytic}

\begin{proposition}\label{prop:explicit-analytic}
For every positive multiple $N$ of $606433$, the rational Euler determinant
satisfies
\begin{align}
 \log\sup_{|h|\le e^{-AN}}|F_N(\zeta(2)+h)|
 &\le-DN^2+(38\log N+24\cdot10^{17}+200)N\notag\\
 &\le-DN^2+10^{20}N\log(eN).
 \label{eq:explicit-analytic}
\end{align}
\end{proposition}

\subsubsection{The comparison measure and its local mass}

We use the comparison construction of \cite[Sections~3--5 and~13--14]{z2}.
Let $[A_0,B_0]$ denote its positive contact interval. Exact comparisons
with the archived rational endpoint rectangle give
\[
 10^{-7}<A_0<10^{-6},\qquad 1<B_0<2,\qquad B_0-A_0>1.
\]
Write $\nu$ for the comparison measure including the final signed Green
correction. We establish the explicit bounds
\begin{equation}\label{eq:nu-explicit}
 \operatorname{supp}\nu\subset[-2,2],\qquad
 \|\nu\|_{\rm TV}<2,\qquad
 |\nu|(B(z,r))\le C\sqrt r,\quad C=10^{17},\quad0<r\le1.
\end{equation}

The contact density relative to arcsine measure is
\[
 -\tfrac12(B_0-x)(x-A_0)h(x),\qquad
 h(x)=\int_0^\infty
 \frac{b_\rho(s)}{(x+s^2)\sqrt{(s^2+A_0)(s^2+B_0)}}\,ds.
\]
Here $|b_\rho|\le3$. Splitting at $s=1$ shows
\[
 |h(x)|\le3\int_0^\infty(s^2+10^{-7})^{-2}\,ds
 \le3\cdot10^{14}+1<4\cdot10^{14}.
\]
Since $(B_0-x)(x-A_0)<1$, the relative density is at most
$2\cdot10^{14}$. Arcsine measure on an interval of length at least one
assigns an interval of length $2r$ mass at most $6\sqrt r$. The negative
part $\rho(y)\,dy$, pushed forward by $y\mapsto-y^2$, contributes at most
$3r$, since $y\ge s_2>0.47$ and $0\le\rho\le1$.

The correction is a disk charge $\Sigma=\sigma+T_0$ minus its sweep
onto the contact interval. Its support in disk coordinates is contained
in $[-0.36,-0.26]$. The inverse map
\[
 z(q)=A_0+\frac{B_0-A_0}{4}(q+q^{-1}+2)
\]
maps this band into $[-2,-0.2]$ and has $|z'(q)|>1$ there. The positive
arcsine charge has mass $3/(4\cdot10^9)$, support length greater than
$0.07$, and relative density less than twice its mass. The exact coefficient
test is $c_0>2\sum_{j\ge1}|c_j|$.

The $24{,}576$ step transfers have densities $0\le k_i<1$ and total
variation less than $1/100$; the regenerated witness gives the sharper
bound $8.29\cdot10^{-6}$. Their combined absolute disk density is at most
$24{,}576$, so their physical local-mass contribution is at most $49{,}152r$.
For a source $z_0\in[-2,-0.2]$, its sweep has relative arcsine density
\[
 \frac{\sqrt{(A_0-z_0)(B_0-z_0)}}{x-z_0}
 \le\sqrt{\frac{B_0-z_0}{A_0-z_0}}<5.
\]
These bounds prove \eqref{eq:nu-explicit}, with considerable room. Total
variation uses positivity and mass $\delta<1$ of the original measure and
the fact that sweeping does not increase the charge's total variation.
The exact inequality $\sigma(K)\ge7\sum_i k_i h_i^2$ also passes the
witness check; it is the manuscript's sufficient condition for preserving
the physical-axis contact inequality.

\subsubsection{Finite energy and the negative lattice}

Let $\ell$ be the corrected contact constant and put
\[
 S(x)=2U_\nu(x)-Q(x)-\ell\le0\quad(x\ge0),\qquad
 W(y)=\bigl(2U_\nu(-y^2)-(A-L(y))-\ell\bigr)_+.
\]
At $x=1\in[A_0,B_0]$, the ball estimate gives
$|U_\nu(1)|\le2C+4$ and $|Q(1)|<8$, hence $|\ell|\le4C+16$.
For $x\ge4$, the support and variation bounds imply
$2U_\nu(x)\le4\log(x+2)$, while
$Q(x)\ge\pi\sqrt x-\log(x+1)$. The tangent inequality for $\log$ at
10, together with $\log10<3$, gives
\[
 \log(x+2)\le2\log(\sqrt x+1)
 <\sqrt x/5+5.
\]
It follows that $S(x)+\sqrt x\le25+|\ell|$. For $0\le x\le4$, use
$S\le0$. Reserving $e^{-\sqrt x}$ in the reference measure therefore
costs at most $(4C+41)N$ in the logarithm of the determinant.

Apply the finite energy inequality of Lemma~\ref{lemma:finite-energy} with radius $N^{-2}$
and exponent $1/2$. Its contribution is at most $(2\log N+4C)N$.
To handle the lattice, truncate the logarithm below at $-2\log N$.
The potential changes by at most $2C/N$, and $W$ by at most $4C/N$.
Changing both the inclusive mesh sum and the integral costs at most
$12C/N$ in normalized energy.

For a fixed source point in $[-2,2]$, the distance to $-y^2$ is at most
three and is monotone on at most two intervals. Thus the variation of its
truncated logarithm is at most $2\log(3N^2)$. The variation of the
truncated $2U_\nu$ is at most $8\log(3N^2)$. Moreover
\[
 J_s(y):=\int_0^s\log|y^2-u^2|\,du
 =(y+s)\log(y+s)-(y-s)\log|y-s|-2s
\]
is increasing in $y>0$ and has absolute value at most four in the ranges
used here. Consequently $\operatorname{Var}L\le32$ and $|A-L|<21$.
The usual variation bound for an inclusive Riemann sum, including its
extra endpoint, now gives
\begin{equation}\label{eq:lattice-explicit}
 \frac1N\sum_{i=s_2N}^{N}W(i/N)
 \le\int_{s_2}^{1}W(y)\,dy+
 \frac{24\log N+16C+83}{N}.
\end{equation}
For completeness, the endpoint term is at most
$8\log N+4\log3+4C+37$; adding the variation and truncation terms yields
\eqref{eq:lattice-explicit}. Circle energy, the lattice, and the reserved
ray factor therefore contribute at most
\[
 (26\log N+24C+124)N.
\]
The estimate applies to every configuration in Andreief's integral.

\subsubsection{Measure factors and exact normalization}

The elementary density estimate
$\rho_E(x)\le100(1+x^2)e^{-\pi x}$ holds for $x\ge0$. For $x\le1$ use
$\sinh(\pi x)\ge\pi x$, $\cosh\pi<12$, and $e^\pi<24$; for $x\ge1$
use $\sinh(\pi x)\ge e^{\pi x}/3$. Scaling $t=N^2z$ and using the
favorable left and right product sums bounds the physical measure by
\[
 50N^3(z^{-1/2}+z^{1/2})e^{-NQ(z)}\,dz.
\]
The atomic identity $|C_j(-i^2)|=i(i+j-1)!/(i-j)!$, and
\[
 \log(n!)=n\log n-n+E(n),\qquad
 E(0)=0,\quad0\le E(n)\le1+\log(n+1),
\]
bound a scaled atom by $1000N^9e^{N(L(i/N)-A)}$.
Indeed its logarithmic error is at most
$6\log N+3(1+\log(2N+1))$. The physical reference measure has mass
\[
 \int_0^\infty(z^{-1/2}+z^{1/2})e^{-\sqrt z}\,dz=6;
\]
including the atomic counting measure gives total mass at most $8N$.
Ignoring the favorable factor $1/r!$ in Andreief's identity, these factors
cost at most $(10\log N+10)N$.

Let $k=m_1+m_2+m_3$ and $r=\delta N$. The exact logarithm of the remaining
normalization is
\begin{align*}
 B_N={}&2r\log(N!)-r\log((2m_3)!)\\
 &-\sum_{j=0}^{r-1}\{\log((2m_1+2j)!)+\log((2m_2+2j)!)\}\\
 &+[2r(k-N)+2r(r-1)]\log N.
\end{align*}
Bound the positive factorial by $N\log N-N+1+\log N$ and the negative
factorials by $n\log n-n$. All powers of $\log N$ cancel exactly in
the leading term. The function $2x(\log(2x)-1)$ has variation less than
six on $(0,2)$, so the two remaining left sums have total integral error
at most $12$, or safely $20$, before multiplication by $N$. Hence
\[
 B_N\le-K_0N^2+(2\log N+22)N.
\]
Adding all errors gives $38\log N+24C+156$ times $N$, which is bounded
by the error in \eqref{eq:explicit-analytic}. The leading expression
$K_0-\delta\ell+I(\nu)-\int W$ is precisely the corrected continuum
quantity certified to be at least $D$. This proves the proposition.

\subsection{The two cubic families}
\label{sec:z3-analytic}

\begin{proposition}\label{prop:z3-analytic}
With the parameters just specified, for every allowed stage $N\ge10^{20}$,
\begin{equation}\label{eq:z3-analytic}
 \log\sup_{|z-\zeta(3)|\le e^{-AN}}|F_N(z)|
 \le -(D_{\rm r}-E)N^2+C_{\rm an}N\log(eN).
\end{equation}
\end{proposition}

\subsubsection{The first cubic contour}

The mixed-energy construction in \cite[Sections~2--6]{z3} supplies
the following exact comparison data. Its contour has length less than $320$, contained in
$|z|<2$, $\Re z<-0.2$. Its distance from each uncancelled product factor
is greater than $d_0=10^{-18}$. To make this geometric assertion explicit,
write the pre-M\"obius curve as
$w=\cos\theta+i\sin\theta P(\cos\theta)$.
The exact Bernstein coefficients on two halves give
\[
 \frac{27976158391}{3500000000000}\le P(x)
 \le\frac{1085277860327}{3500000000000}\quad(-1\le x\le1).
\]
The M\"obius map has lower distance ratio $1/200$ and derivative less than
$20$. Its real endpoint gaps from the active pole interval exceed
$10^{-7}$. Taking the inverse image of a real pole, either its horizontal
distance from the contour is at least $10^{-9}/2$, or the bound
$P>10^{-4}$ supplies a vertical distance of at least $10^{-13}/2$.
After the lower distance ratio, $d_0$ is valid. The remaining zero interval
is separated by real parts by more than $0.2$.

For the signed comparison measure $\nu=\eta+\tau-\widehat\tau$, elementary
arcsine estimates give
\[
 \|\nu\|_{\tv}<256,\qquad
 |\nu|(B(z,r))\le10^6r^{1/3}\quad(0<r\le1).
\]
For example, the real density relative to arcsine measure on $[0,b]$
has absolute value at most $8(1+|\log x|)$. Its total variation is below
$128$ and its disk mass is at most $352r^{1/3}$. The contour density has
supremum below one and total variation below $0.2$; the corresponding
sweep density relative to arcsine measure is below $15$.
These estimates prove the displayed rounded constants.

Apply the finite energy inequality of Lemma~\ref{lemma:finite-energy} with circle radius
$N^{-3}$. The circle error is at most $(3\log N+6\cdot10^6)N$.
Writing $S=2U_\nu-V-c\le0$ on the physical ray, the explicit growth
estimate gives $S(x)+\sqrt{x}\le6\cdot10^6+20000$.
Hence $S+\sqrt{x}/N\le(6\cdot10^6+20000)/N$:
one may reserve $e^{-\sqrt{x}}$ in a finite reference measure at this explicit cost.

After cancelling the largest prefix, each of the three physical numerator
products has logarithmic Riemann-sum error at most $2\log N+2$.
On the contour the four products together have error at most $8/d_0$.
The physical density and contour differential are dominated by a common
prefactor $e^{8/d_0+20}N^{10}$; the combined reference mass is less than
$400$. Lemma~\ref{lemma:odd-normalization} bounds the exact scalar
normalization error by $(2\log N+16)N$.
Together these estimates give the sharper intermediate bound
\[
 \log\sup|F_N|
 \le-(D_{\rm r}-E)N^2+
 (15\log N+8\cdot10^{18}+12\cdot10^6+20043)N,
\]
which implies \eqref{eq:z3-analytic} with $C_{\rm an}=10^{20}$.

\subsubsection{The second cubic contour and its admissible progression}

In the rest of this subsection, $A,D_{\rm r},E$ denote the exact
certificate values for cubic II, before the outward rounding in
Section~\ref{subsec:inputs}.
We first prove the finite estimate for these exact values. Restricting its
disk and decreasing its decay rate then gives the table's version of
Proposition~\ref{prop:z3-analytic}.

For the second cubic witness put
\[
 U=\frac{155939}{200000},\qquad v_0=\frac{779694999999}{10^{12}},
 \qquad a=\frac7{500000000},\qquad
 b=\left(\frac{177408692451}{200000000000}\right)^2.
\]
The contour has right intercept $-U^2$ and the physical comparison
interval is $J=[a,b]$. The progression $N\equiv12800\pmod{10^{12}}$
gives
\[
 \{UN\}=\frac{12}{125},\qquad
 \{v_0N\}=\frac{7499999}{78125000},
\]
both between $0.09$ and $0.91$. The window lengths and $h=\delta N$
remain integers on this progression.

Write the rational contour as a M\"obius image followed by the quadratic
map $t\mapsto t+q_0(t^2-1)$, with $-0.1<q_0<0$. Its lower distance
ratio is greater than $1/1000$, its derivative is less than $20$, its
length is less than $1000$, and it lies in $|z|<3$, $\Re z<-0.6$.
These facts follow from the exact height enclosure
\[
 \frac{17752768383}{200000000000}\le P(x)
 \le\frac{2285030779989}{5000000000000},
 \qquad \sum j|h_j|=\frac{574112126427}{10^{12}}<1.
\]
The left intercept is $-1339720124803/10^{12}<-1.3$.
The same inverse-image argument as above, now using the fixed fractional
grid gaps, proves
\begin{equation}\label{eq:z3-lattice-gap}
 \operatorname{dist}(-(j/N)^2,\Gamma)>\frac{10^{-15}}N
 \qquad(0\le j\le N).
\end{equation}
Indeed the nearest real grid point has endpoint gap greater than $0.06/N$.
Its inverse image is more than $10^{-3}/N$ from each endpoint; either
horizontal separation or $P>10^{-4}$ then supplies the stated bound.
The contour encloses precisely the poles with $j/N>U$.

\subsubsection{A finite signed-particle representation}

Let $\mathcal B$ be that upper pole set and $O$ the remaining active poles.
First fix the physical particles and the occupied subset of $O$.
Apply the exact complement identity only to the occupied subset $S$ of $\mathcal B$:
\begin{equation}\label{eq:z3-complement}
 \Delta(S)^2\prod_{s\in S}w_s
 =\Delta(\mathcal B)^2\prod_{b\in\mathcal B}w_b\,
  \Delta(\mathcal B\setminus S)^2
  \prod_{t\in \mathcal B\setminus S}\frac1{w_tP'_{\mathcal B}(t)^2},
 \qquad P_{\mathcal B}(z)=\prod_{b\in\mathcal B}(z-b).
\end{equation}
The weights include the squared cross factors with the fixed particles.
If $P_O$ is the polynomial of the lower poles and
$Q_N(z)=\prod_{i=1}^3\prod_{j=1}^{m_i}(z+(j/N)^2)$, the omitted-node
weight is a residue of
\[
 \frac{P_O(z)}{(-z)Q_N(z)P_{\mathcal B}(z)
                 \prod_{x\text{ fixed}}(z-x)^2}.
\]
All enclosed poles are in $\mathcal B$, so the contour conversion is exact.
The resulting signed empirical measure $\sigma$ consists of positive
physical particles, positive occupied lower poles, the entire positive
background $\mathcal B$, and negative contour holes. It has mass $\delta$ and
total variation at most four. There are no negative real lattice atoms.
Opposite signs have the separation \eqref{eq:z3-lattice-gap}; physical
particles have the still larger real-part separation from the contour.

The comparison measure is
\[
 \nu=\eta_a+\rho-\tau_H-\widehat{\rho-\tau_H},\qquad
 \rho=(-u^2)_*(\boldsymbol1_{[v_0,1]}\dd u),
\]
where $\tau_H$ is the signed contour trial and the hat denotes sweep onto
$J$. Relative to unit arcsine measure $\omega_J$, its real density is
\[
 \frac{\dd\eta_a}{\dd\omega_J}(x)=\delta+
 \frac12\int_0^\infty c_0(u)
 \left\{\frac{\sqrt{(a+u^2)(b+u^2)}}{x+u^2}-1\right\}\dd u,
 \qquad |c_0(u)|\le3.
\]
For $u\le1$ the absolute bracket is at most $2/a+1$; for $u\ge1$ it is
at most $2/u^2$. Thus this density is bounded by $10^9$.
The contour density is bounded by $725680688317/10^{12}<1$;
the sweep density relative to $\omega_J$ is bounded by $20$.
The elementary arcsine interval estimate, together with the contour
distance ratio, gives the sufficient bounds
\begin{equation}\label{eq:z3-improved-regularity}
 \|\nu\|_{\tv}<10^{10},\qquad
 |\nu|(B(z,r))\le10^{12}r^{1/3},\qquad |c|<10^{14},
\end{equation}
where $c$ is the contact constant on $J$.

Smear each signed atom on its circle of radius $N^{-3}$.
For $N\ge10^{20}$ opposite-sign circles are disjoint; their interactions
are unchanged by the mean-value property. Averaging same-sign pairs can
only increase their interactions. The diagonal and cross-potential
payments are therefore at most
$(12\log N+24\cdot10^{12})N$ in the full logarithm.
On the physical ray, the certified contact inequality is valid on all
of $[0,\infty)$, including the detached interval $[0,a]$.
If $S=2U_\nu-V-c$, then $S\le0$ and the explicit growth estimate gives
$S+\sqrt{x}<10^{15}$. Thus the physical reference tail can be reserved
at cost $10^{15}N$, by the same convex-combination argument as above.

\subsubsection{Preserving the Gaussian correction}

The Gaussian witness has 137 terms
\[
 f(z)=\sum_j q_j\left|
 e^{-|z-c_j|^2/(2s_j^2)}-e^{-|z-\overline{c_j}|^2/(2s_j^2)}\right|,
 \qquad q_j,s_j,\Im c_j>0.
\]
It is nonnegative, zero on the real line, and has global Lipschitz
constant $L_f\le2\sum q_j/s_j<7881<10^{15}$.
The absolute values preserve the Dirichlet norm of the source odd
reflected sum, because all summands have the same sign in each half-plane.
Let $a_0$ be the negative of the directed upper moment and $G$ the
directed upper norm. Interpreting their hexadecimal endpoints as exact
dyadic rationals gives
\[
 0<a_0<1<G<3,\qquad
 d_*:=\frac{80167677583}{250000000000000000000}\le\frac{a_0^2}{G}.
\]
The actual holes give a nonpositive pairing with $f$, and all real
particles give zero. Hence $\int f\dd(\sigma-\nu)\le-a_0$.
Circle smoothing changes it by at most $\varepsilon=4L_f/N^3$.
Lemma~\ref{lemma:dirichlet-test} yields
\[
 I(\sigma_r-\nu)
 \le-\frac{\max(0,a_0-\varepsilon)^2}{G}
 \le-d_*+\frac{8L_f}{N^3}.
\]
The last inequality uses $\max(0,a-\varepsilon)^2\ge a^2-2a\varepsilon$.
Thus the full logarithmic payment for preserving the gain is at most
$8\cdot10^{15}/N$; the bound holds throughout the stated progression.

\subsubsection{Lattice pressure, products, and the finite budget}

Put $\mathfrak p(z)=L(z)+2U_\nu(z)-c$. The continuum contour inequality
is $\mathfrak p\ge A$, which is favorable for negative holes.
The remaining lattice contribution is bounded by
\[
 \frac1N\sum_{j/N>U}\bigl(\mathfrak p(-(j/N)^2)-A\bigr)
 +\frac1N\sum_{s_4<j/N<U}
       \bigl(\mathfrak p(-(j/N)^2)-A\bigr)_+.
\]
Clip logarithmic potentials below $\log N^{-3}$. Their uniform change
is at most $6\cdot10^{12}/N$ by \eqref{eq:z3-improved-regularity}.
For fixed $w$, the function $u\mapsto|-u^2-w|$ has at most two monotone
pieces, so the clipped potential has variation at most
$(12\log N+8)10^{10}$. Also $\operatorname{Var}L\le40$ and $|L|\le20$
on the relevant real interval. Using
$(\operatorname{Var}f+2\|f\|_\infty)/N$ for a lattice sum with arbitrary
interval endpoints gives total payment at most
$(10^{13}\log N+10^{16})N$ in the full logarithm.

To identify its leading term, let $G_J$ be the Green kernel of
$\C\setminus J$ and write
\[
 I_G(\tau)=\iint G_J(z,w)\dd\tau(z)\dd\tau(w).
\]
Let $c_J$ be the contact constant for $\eta_a$, and put
$F_a=2U_{\eta_a}-c_J+L$ and
$B_{v_0}=\int F_a\dd\rho-I_G(\rho)$.
Abbreviate $p=\mathfrak p(-u^2)$. Expanding the Green energy and using
$(p-A)_+-(p-A)=(A-p)_+$ gives the exact identity
\begin{align*}
 I_G(\rho-\tau_H)&+\int_U^1(p-A)\dd u
                    +\int_{s_4}^U(p-A)_+\dd u\\
 ={}&I_G(\tau_H)+B_{v_0}-(1-v_0)A
       +\int_{s_4}^{v_0}(p-A)_+\dd u
       +\int_{v_0}^U(A-p)_+\dd u.
\end{align*}
This is exactly the source omitted-pole expression, including its short
band $[v_0,U]$, detached-slit correction and joint positive-part estimate.
Subtracting $d_*$ once gives the recorded leading rate $-(D_{\rm r}-E)$
after scalar normalization.

The distance in \eqref{eq:z3-lattice-gap} decreases with $N$.
Lemma~\ref{lemma:logarithmic-mesh} controls the resulting product errors:
if
$|j/N-w|\ge c_1/N$ and $|w|\le2$, clip $\log|u-w|$ at $c_1/(2N)$.
Grid values are unchanged, its variation is at most $2\log(6N/c_1)$,
and the integral clipping loss is at most $c_1/N$. Therefore
\[
 \left|\sum\log|j/N-w|-N\int\log|u-w|\dd u\right|
 \le2\log(6N/c_1)+c_1
\]
on intervals with grid endpoints. Factor $z+u^2=(u-w)(u+w)$ and use
$c_1=10^{-16}$ to obtain, uniformly on the contour,
\[
 \left|\log\left|\frac{(-z)Q_N(z)}{P_{\mathcal B}(z)P_O(z)}\right|-NL(z)\right|
 \le20\log N+1000.
\]
For an active real site the exact unscaled slope weight is
\[
 a_i=\frac{2\prod_{j=1}^4(i+m_j)!/(i-m_j-1)!}{(N-i)!(N+i)!}.
\]
Elementary factorial inequalities give
$|\log(a_i/N^{2(\sum m_j-N)+4})-NL(-(i/N)^2)|\le10\log N+20$.
The physical product estimate is unchanged from the first cubic family.
A common particle prefactor $e^{1100}N^{24}$ covers these bounds.
There are at most $4N$ signed particles, at most $2^N$ lower subsets,
and $N+1$ possible physical counts. Reference masses, products and
counting together cost at most $10^6N\log(eN)$.

The scalar normalization still has error $(2\log N+16)N$.
We have therefore proved the following explicit budget:
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Source of error & Additive error in $\log\sup|F_N|$\\
\midrule
Circle diagonals and potentials & $(12\log N+24\cdot10^{12})N$\\
Physical reference tail & $10^{15}N$\\
Lattice pressure sums & $(10^{13}\log N+10^{16})N$\\
Smoothed Gaussian gain & $8\cdot10^{15}/N$\\
Products, measures and counting & $10^6N\log(eN)$\\
Scalar normalization & $(2\log N+16)N$\\
\bottomrule
\end{tabular}
\end{center}
For $N\ge10^{20}$ their sum is less than $10^{30}N\log(eN)$, hence
also less than the stated $10^{100}N\log(eN)$.
This proves Proposition~\ref{prop:z3-analytic} for the second cubic family.

\subsection{The quintic family}
\label{sec:z5-analytic}

\begin{proposition}\label{prop:z5-analytic}
For every positive multiple $N$ of $12800$,
\begin{align}
 \log\sup_{|v|\le e^{-AN}}|F_N(\zeta(5)+v)|
 &\le -(D_J-E)N^2+(21\log N+1006012050)N\notag\\
 &\le -(D-E)N^2+10^{12}N\log(eN).
 \label{eq:z5-analytic}
\end{align}
\end{proposition}

\subsubsection{Contour geometry and the comparison measure}

We use the six-window comparison data of \cite[Sections~2--3 and~6--9]{z5}.

The source ellipse is
\[
 z=-c+(R-c)\cos\theta+iB_\Gamma\sin\theta,
\]
where
\[
 R=1.035185113817,\quad c=0.529092556909,\quad
 B_\Gamma=0.241463653295.
\]
Its real tips are $-R$ and $-e$, where $e=2c-R=0.023000000001$.
Exact rational comparison gives
\[
 \frac{B_\Gamma}{R-c}>0.4,\quad R-1>0.03,\quad
 s_6^2-e>0.006,\quad e-s_5^2>0.005.
\]
Cancel the longest numerator prefix first. The remaining poles lie in
$[-1,-s_6^2]$, whose distance from the ellipse is at least
\[
 \frac{B_\Gamma}{R-c}\min(R-1,s_6^2-e)>0.0024.
\]
All remaining numerator zeros lie in $[-s_5^2,0]$, with real-part
separation greater than $0.005$. Consequently every uncancelled factor
has distance greater than $d_0=10^{-3}$ from zero on the contour.
Also $|z|<2$, $\Re z<-0.02$, and the ellipse length is below $10$.

The real comparison interval is
\[
 J=[a,b]=[0.000140871946,0.867883799441].
\]
Write $\omega$ for its unit arcsine measure. The signed real measure
$\eta_0=f\omega$ has
\[
 f(x)=\delta+\frac12\int_0^\infty w_0(u)
 \left(\frac{\sqrt{(a+u^2)(b+u^2)}}{x+u^2}-1\right)\dd u,
 \qquad |w_0(u)|\le3.
\]
Split at $u=1$. The bracket is bounded in absolute value by $20001$
below this point and by $2/u^2$ above it. Hence $|f|<10^5$.
As $b-a>0.8$, the elementary arcsine bound gives
$\omega(B(z,r))\le8\sqrt r$ for $0<r\le1$.

The contour charge $\tau$ uses two small left arcs, parameterized by
\[
 y=w(1+\cos\varphi)/2,\quad
 w=0.067938682545,
\]
in the source coordinate $z(y)=-R+(R-c)y+iB_\Gamma\sqrt{y(2-y)}$.
Each arc has measure $g(\varphi)\dd\varphi/(2\pi)$, where
\[
 g(\varphi)=m+2\sum_{j=1}^{18}c_j\cos(j\varphi),\qquad
 m=0.019002722750.
\]
The exact witness satisfies
\[
 m+2\sum c_j=0,\qquad
 -c_1-\sum_{j=2}^{18}j^2|c_j|=553052240497/10^{14}>0,
 \qquad m+2\sum|c_j|<1.
\]
Using $|T'_j|\le j^2$ for the Chebyshev polynomials proves positivity
of $\tau$ and its total mass $m<0.02$.
The real cosine coefficient $(R-c)w/2$ exceeds $1/100$; thus a disk
of radius $r$ restricts $\cos\varphi$ to an interval of length at most
$200r$. The arcsine estimate gives $\tau(B(z,r))\le40\sqrt r$.

The sweep to $J$ of a contour point has density relative to $\omega$
\[
 \Re\frac{\sqrt{a-z}\sqrt{b-z}}{x-z}.
\]
Its absolute value is below $150$, since the numerator is below $3$
and $|x-z|>0.02$. For $\nu=\eta_0+\tau-\operatorname{Sweep}_J\tau$
we consequently obtain the explicit common bounds
\begin{equation}\label{eq:z5-ball}
 \|\nu\|_{\tv}<2\cdot10^5,\qquad
 |\nu|(B(z,r))\le10^6r^{1/3},\qquad
 \operatorname{supp}\nu\subset\{|z|\le2\}.
\end{equation}
The stronger square-root estimates above imply the displayed ball bound.

\subsubsection{Energy, products, and normalization}

Taking absolute values in the mixed determinant representation gives
positive particles on the ray and contour. Apply the circle estimate
\eqref{eq:circle} with radius $N^{-3}$ and \eqref{eq:z5-ball}.
Its logarithmic error is at most $(3\log N+6\cdot10^6)N$.
The contact constant $c_0$ satisfies $|c_0|<10^7$: at the midpoint of
$J$, the positive and negative parts of the potential are bounded by
$4\cdot10^5$ and $3\cdot10^6$, respectively, and the real field is
bounded by $100$.

Let $S(x)=2U_\nu(x)-V(x)-c_0\le0$ on the ray. For $x\ge4$,
$\sum s_i<1$ gives $V(x)\ge2\pi\sqrt x-\log(x+1)$, so
\[
 S(x)+\sqrt x\le(4\cdot10^5+1)\log(x+2)-5\sqrt x+10^7<10^9.
\]
The last comparison follows from
$\log(x+2)\le2\cdot10^{-6}\sqrt x+28$.
For $x\le4$ use $S\le0$ directly. Therefore
\[
 S(x)+\sqrt x/N\le10^9/N.
\]
Reserving $e^{-\sqrt x}$ from the ray density costs at most $10^9N$
in the full logarithm.
The source joint-energy identity retains the exact leading bound
\[
 C^*+\delta c_0-I(\nu)
 =-D_{J,\mathrm{actual}}+I_G(\tau)\le-D_J+E.
\]

For each numerator interval, the elementary right-sum estimate is
\[
 0\le\sum_{j=1}^{sN}\log(x+(j/N)^2)
 -N\int_0^s\log(x+u^2)\dd u\le2\log N+2.
\]
There are five numerator products after cancellation; the denominator
has the favorable sign. The quintic physical density satisfies
\[
 \rho_5(x)=\frac{(2\pi)^4}{12}x^5\sum_{j\ge1}j^4e^{-2\pi jx}
 \le10^6(1+x^5)e^{-2\pi x}.
\]
Indeed $\sum j^4q^j=q(1+11q+11q^2+q^3)/(1-q)^5$;
split at $x=1$ and use $1-e^{-u}\ge u/(1+u)$ on the small interval.
After $t=N^2x$, the common rational scaling is removed and the physical
measure is bounded by
\[
 e^{24}N^{16}(x^{-1/2}+x^2)e^{-NV(x)}\dd x.
\]
The reserved reference measure has mass
$\int_0^\infty(x^{-1/2}+x^2)e^{-\sqrt x}\dd x=242$.

On the contour the six uncancelled product intervals have total
Riemann-sum error at most $12/d_0=12000$.
The residue representation of the slope, containing $t^2R_N(t)\dd t$,
gives the bound
\[
 N^6e^{12/d_0+2}e^{-N(A-L(z))}|\dd z|
\]
after the same scaling. The contour reference mass is below $10$.
Andreief's identity for the sum of these two measures includes all
mixed choices. Dropping its favorable $1/h!$, the products, prefactors,
and reference masses therefore cost at most
$(16\log N+12000+30)N$.

Lemma~\ref{lemma:odd-normalization} gives, with the source leading scalar
$C^*$, the sufficient bound
\[
 B_N\le C^*N^2+(2\log N+20)N.
\]
Adding the four payments gives
\[
 (3\log N+6\cdot10^6)N+10^9N
 +(16\log N+12030)N+(2\log N+20)N,
\]
which is \eqref{eq:z5-analytic}. This proves
Proposition~\ref{prop:z5-analytic}.

\section{Finite arithmetic estimates}\label{sec:arithmetic}

Write $b_N(p)=-v_p^{\rm G}(F_N)$, so that
$\log\alpha_N=\sum_pb_N(p)\log p$.
The local valuation formulas in the source papers give continuum
profiles for this sum. We bound their finite-count discrepancies,
exceptional-prime contributions and prime-summation errors.

\subsection{A uniform local module bound}
\label{sec:uniform-module}

The Euler valuation formulas use upper bounds for local image lengths.
The following elementary lemma makes the rational rank bounds valid
at every prime where the pairing is integral.

\begin{lemma}\label{lem:uniform-module}
Let $p$ be a prime, $A\in M_{n_1,n_2}(\mathbb Z_p)$,
$b\in\mathbb Z_p^{n_1}$, and $c\in M_{1,n_2}(\mathbb Z_p)$. Put
\[
 B=\begin{pmatrix}A&pb\\pc&0\end{pmatrix},\qquad
 r_1=\operatorname{rank}_{\mathbb Q_p}(A\mid b),\qquad
 r_2=\operatorname{rank}_{\mathbb Q_p}\binom A c.
\]
The image of $B$ over $\mathbb Z_p/p^2\mathbb Z_p$ has length at most
$r_1+r_2$. An absent extra row or column is allowed.
\end{lemma}
\begin{proof}
Write $a_0=\operatorname{rank}_{\mathbb Q_p}A$,
$\alpha=\operatorname{rank}_{\mathbb F_p}(A\bmod p)$, and
$r=\operatorname{rank}_{\mathbb Q_p}B$. The $\alpha$ unit Smith factors
contribute length two each; at most $r-\alpha$ remaining factors contribute
one each. Therefore the image length is at most $\alpha+r$.
If $\alpha<a_0$, adjoining the last row or column gives
$r\le\min(r_1,r_2)+1$. Hence the length is at most
\[
 a_0-1+\min(r_1,r_2)+1\le r_1+r_2.
\]
If $\alpha=a_0$, an $a_0$-minor of $A$ is a unit. Integral invertible
row and column operations reduce $A$ to an identity block of size $a_0$
and a zero block. Eliminating its couplings with $pb,pc$ changes the
remaining corner only by a multiple of $p^2$. The residual column and
row have disjoint supports and lengths at most $r_1-a_0$ and $r_2-a_0$.
Adding the identity block gives $r_1+r_2$. Zero padding handles absent
extra rows and columns.
\end{proof}

For the weighted local modules in \cite[Section~7]{z2}, the pairing has
exactly this block form modulo $p^2$. Its coefficients are integral at
the manuscript's good primes. A rational matrix has the same rank over
$\mathbb Q_p$ as over $\mathbb Q$, so every proved rational rank upper
bound may be used. A local form multiplied by $p$ has length at most
its rational rank as well. Thus the upper bounds require no exclusion
for rational minors, including those in the finite exact-rank table.

\subsection{A common odd-order clearance estimate}\label{subsec:clearance}

\begin{lemma}[Common clearance for the cubic and quintic families]
\label{lem:common-odd-clearance}
Let $s\in\{3,5\}$ and let $\mathcal F_{s,X}$ be the corresponding
moment functional. Suppose $N\ge4$, the integers $m_i,h$ are positive,
$h<N$, and $\sum_i m_i+2h<3N$. Put
\[
 W_N(t)=\prod_i\frac{D_{m_i}(t)}{(m_i!)^2},\qquad
 C_0^*(t)=1,\qquad
 C_j^*(-x^2)=\frac{2\prod_{a=0}^{j-1}(x^2-a^2)}{(2j)!}\quad(j\ge1),
\]
and define the normalized determinant by
\[
 F_N(X)=\det\left[(N!)^2\mathcal F_{s,X}
       \left(\frac{W_N(t)C_j^*(t)C_k^*(t)}{D_N(t)}\right)
                              \right]_{0\le j,k<h}.
\]
Then, for every prime $p$,
\begin{equation}\label{eq:common-odd-clearance}
 -v_p^{\rm G}(F_N)
 \le h\left(9\lfloor\log_p(9N)\rfloor+v_p(24)\right).
\end{equation}
\end{lemma}

\begin{proof}
The identities
\begin{align*}
 \frac{D_m(-x^2)}{(m!)^2}
 &=(-1)^m\binom{x-1}{m}\binom{x+m}{m},\\
 C_j^*(-x^2)&=\binom{x+j}{2j}+\binom{x+j-1}{2j}\quad(j\ge1)
\end{align*}
show that every numerator has even integer-valued pullback. The
polynomials $C_j^*(-x^2)$ vanish at $0,\ldots,j-1$ and take value
one at $j$. Successive interpolation therefore expands each numerator
integrally in the $C_l^*$ basis. Its degree in $t$ is below $3N-2$;
in particular all indices satisfy $l\le4N-2$. Set
$R=2N$ and $L=\lfloor\log_p(4R+4)\rfloor$.

For $l\le N$, the residue denominator satisfies
\[
 \frac{(N!)^2}{D_N'(-i^2)}
 =(-1)^{i-1}2i^2
       \frac{\binom{2N}{N-i}}{\binom{2N}{N}}.
\]
Legendre's formula bounds the factorial-ratio loss by $L$, while
$C_l^*(-i^2)$ is integral. The cubic pole functional loses at most
$3L+v_p(2)$ and the quintic pole functional at most $5L+2v_p(2)$.
At $l=N$ the additional constant quotient has moment $1/4$ or $5/12$,
respectively. All these losses are bounded by $9L+v_p(24)$.

For $l\ge N+1$, put $k=l-N-1$. The denominator divides the central
polynomial. After multiplication by $x^s$, its quotient is an
integer-valued product of $x^{s+2}$ and two length-$k$ binomial
polynomials, multiplied by an integral factor and the scalar
\[
 \frac{(N!)^2(k!)^2}{(2l)!}
 =\frac{1}{l^2\binom{2l}{l}\binom{l-1}{N}^2}.
\]
The scalar loses at most $5L$. With $\mathcal B(x^a)=B_a$, the
polynomial moments have the exact common form
\[
 \mathcal F_{s,X}(q)
 =\frac{1}{(s-1)!}\mathcal B\left[
       \left(\frac{\mathrm d}{\mathrm dx}\right)^{s-2}
                         \{x^s q(-x^2)\}\right].
\]
For integer-valued polynomials of degree at most $d$, the identities
\[
 \frac{\mathrm d}{\mathrm dx}\binom{x}{j}
 =\sum_{a=1}^j\frac{(-1)^{a-1}}a\binom{x}{j-a},\qquad
 \mathcal B\binom{x}{j}=\frac{(-1)^j}{j+1}
\]
bound one derivative loss by $\lfloor\log_p d\rfloor$ and the
Bernoulli loss by $\lfloor\log_p(d+1)\rfloor$. Here
$d\le2l-2N+s\le6N+1$, so $d+1<4R+4$.
The resulting high-index losses are at most $7L+v_p(2)$ for $s=3$
and $9L+v_p(24)$ for $s=5$. Both satisfy the claimed common bound.

The integral central expansion introduces no further loss. Multiplying
the entry bound by the determinant dimension and using $8N+4\le9N$
proves \eqref{eq:common-odd-clearance}.
\end{proof}

\begin{corollary}\label{cor:odd-family-clearance}
For the first cubic, second cubic, and six-prefix quintic
families, write $h=\delta N$. Their exact parameter inequalities give
$h<N$ and $\sum_i m_i+2h<3N$, and their prescribed scalar
normalizations equal the central-basis determinant above.
Consequently
\begin{equation}
\label{eq:z3-clearance}
 b_N(p)\le\delta N
       \left(9\lfloor\log_p(9N)\rfloor+v_p(24)\right).
\end{equation}
In all three cases $H=12$ is sufficient in the single-constant form
$b_N(p)\le12N\lfloor\log_p(12N)\rfloor$.
\end{corollary}

\subsection{Arithmetic estimate for the Euler family}
\label{sec:explicit-arithmetic}

\begin{proposition}\label{prop:explicit-arithmetic}
Let $T\ge16000$ and let $N$ be a positive multiple of $606433$ satisfying
$N>27T^2$ and $N/T\ge10^{19}$. For the primitive multiplier
$P_N=\alpha_NF_N$, one has
\begin{equation}\label{eq:explicit-arithmetic}
 \frac{\log\alpha_N}{N^2}\le \Lambda+E_{\rm ar}(N,T),
\end{equation}
where
\begin{align}
 E_{\rm ar}(N,T)={}&
 6\delta\sqrt{\frac{27}{N}}\log(27N)+\frac{4\delta\log2}{N}
 +\frac{6\delta}{T}+\frac{7}{2T^2}\notag\\
 &+\frac{60000(T+1)}{N}+\frac{50\log(3N)}{N}
 +\frac{120(T+1)}{\log^2(N/T)}.
 \label{eq:arithmetic-error}
\end{align}
\end{proposition}

\subsubsection{Clearance and primes below the fixed band}

Write $R_i=(s_i+\delta)N$ and $S=N+R_1+R_2+m_3+1$. The fixed-prefix
clearance estimate in \cite{z2} gives
\[
 b_N(p):=-v_p^{\rm G}(F_N)
 \le6\delta N\lfloor\log_p(8S+8)\rfloor+4\delta N v_p(2).
\]
The exact parameter calculation
\[
 8S+8=\frac{15942448}{606433}N+16<27N\qquad(N\ge606433)
\]
gives a uniform logarithmic clearance bound with $H=27$. In particular $p^2>27N$, $p>5$ implies
the manuscript's enlarged good-prime conditions.
For primes up to $\sqrt{27N}$, use $\pi(x)\le x$ and
$\lfloor\log_p(27N)\rfloor\log p\le\log(27N)$.
For the remaining good primes below $N/T$, use the universal first-layer
bound $b_N(p)\le3\delta N$ and $\vartheta(N/T)\le2N/T$. Their combined
contribution, divided by $N^2$, is at most
\[
 6\delta\sqrt{27/N}\log(27N)+4\delta\log2/N+6\delta/T.
\]
The inequalities on $N,T$ ensure that the split points occur in this order.

\subsubsection{Floor changes and finite local counts}

The continuum source degree $\lfloor2R_i/p\rfloor$ and the finite degree
$\lfloor(2R_i-2)/p\rfloor$ can differ, for $p>2$, only when
$p\mid(2R_i)(2R_i-1)$. Temporarily set aside the primes dividing
\[
 \mathcal B_N=m_3(2R_1)(2R_1-1)(2R_2)(2R_2-1).
\]
Their total logarithmic weight is at most $5\log(3N)$.
Elsewhere the source degrees agree exactly. Root counts agree at the
physical points by definition. The continuum completeness condition
implies the finite condition because $\lceil D_ip/2\rceil\ge D_ip/2$.
The same observation covers the preceding-band source choice.

Put $K_0'=3T+10$ for this paragraph only. It bounds every local feature
dimension, including all shifts and allowed depths. The maximal-class
indicator and the three root-excess indicators cut the reflected interval
into at most five open strips and four isolated boundary points. If a
nonnegative strip cost is at most $B$, its discrete sum differs from
$N$ times its strip integral by at most $14B$: each open interval has
count discrepancy at most two, and each boundary point costs at most
$B$. We use the weaker $20B$.

Finite top lengths differ by at most $1/2$; each initial index formula has
two ceilings and error at most two. Substituting into the source formulas,
and using $|\min x_i-\min y_i|\le\max|x_i-y_i|$, gives the following
sufficient bounds.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Formula & Absolute finite-sum error bound\\
\midrule
Basic restriction dimensions and rank sums & $20K_0'+21$\\
First/second layers and first-jet candidates & $60K_0'+84$\\
Weighted modules & $40K_0'+4$\\
Selective content & $140K_0'+4$\\
Monomial candidate, $\beta\ge1/3$ & $24K_0'+15$\\
\bottomrule
\end{tabular}
\end{center}
For selective content the total depth is at most four, the index is at
most $4K_0'+6$, and the image cap at most $2K_0'$, giving a local bound
$7K_0'$. For the monomial candidate the extra zero-class cost is
$q(2q-1)\le15$, since $q\le3$; the factorial sums cost at most $4K_0'$.
All displayed errors are bounded by $10000(T+1)$ for $T\ge32$.
Lemma~\ref{lem:uniform-module} supplies the rational rank caps without
additional exceptional primes. Thus, for each selected admissible profile,
\begin{equation}\label{eq:local-rounding-explicit}
 b_N(p)\le Nf(p/N)+10000(T+1)
\end{equation}
at every remaining prime in the fixed band.

Each source choice valid in the continuum is evaluated with its own
finite counts, preserving the same admissible upper bound. Summing \eqref{eq:local-rounding-explicit} and using
$\vartheta(3N)\le6N$ gives $60000(T+1)/N$ in normalized error.
On the set-aside band primes, clearance gives $b_N(p)\le6\delta N$,
whereas $f\ge-1$. Replacing their profile contributions therefore costs
at most $10N$ each, or $50\log(3N)/N$ after normalization.

\subsubsection{A bounded-variation profile, including its endpoints}

Use the $1052$ stored affine pieces for $1/32\le\beta\le\beta_{\max}$,
the $314724$ selected pieces for $1/16000\le\beta\le1/32$, and the full
periodic catalogue minimum for $0<\beta<1/16000$. Extend the profile by
zero from $\beta_{\max}$ to $3$.
At every partition endpoint set $f=3$. This convention has no effect on
the continuum integral. It is valid for finite primes: for $p\le N$ use
$b_N(p)\le3\delta N<3N$, and for $p>N$ the raw-integrality and factorial
bound gives
\[
 b_N(p)/N\le\frac{2\delta(s_1+s_2+\delta)}{\beta}<3,
 \qquad
 2\delta(s_1+s_2+\delta)=\frac{882470146484}{367760983489}<3.
\]
Thus primes landing exactly at cell boundaries are included.

The compact profile has exact absolute maximum
$67491733/26683052<3$ and minimum greater than $-1$. For the subsequent
catalogue write $t=1/\beta$ and $A_1=2\delta t$. The two base source
dimensions lie in $[A_1-3,A_1+2]$. Every weighted residual has $R\le5$.
For a selective candidate choose effective depth zero and allocate the
needed depth $d\le2$ to one source. The index is at most $dA_1+5$,
the augmented image cap at most $2A_1+8$, and the ordinary cap at most
$A_1+2$. Subtracting the common leading term leaves at most $13$ per
physical point; integration over length $1/2$ and an initial index at
most three give $R\le19/2<10$. The manuscript proves $R\ge-7$.
Therefore, even for an archived selection that is not the optimal one,
\[
 -7\beta\le f(\beta)\le3\delta+10\beta<3
 \qquad(0<\beta\le1/32).
\]

The six floor rates in $t$ have sum $4673914/606433<8$, giving at most
$8T+7$ floor slabs through $T$. Sorting six affine endpoints introduces
at most 15 crossings and hence 16 subdivisions. There are at most 27
candidates: nine weighted and eighteen selective. They share the same
quadratic coefficient in $t$, so pairwise differences are affine; at
most $\binom{27}{2}=351$ crossings give 352 further selections. After
returning to $\beta$, each selected cost is affine. Counting also the
zero extension, the entire fixed-band profile has at most
\[
 1052+314724+1+16\cdot352(8T+7)\le51000(T+1)
\]
pieces for $T\ge16000$. An affine piece has variation at most six;
its two endpoint jumps cost at most twelve, including the prescribed
point values. Consequently
\begin{equation}\label{eq:profile-variation}
 \|f\|_{\infty,[1/T,3]}\le3,\qquad
 \operatorname{Var}_{[1/T,3]}f\le10^6(T+1).
\end{equation}
This count bounds the tail partition uniformly in $T$.

\subsubsection{The prime sum and the discarded tail}

Broadbent et al. give the explicit estimate
\begin{equation}\label{eq:pnt-explicit}
 |\vartheta(x)-x|\le
 \frac{379}{10^7}\frac{x}{\log^2x}\qquad(x\ge10^{19});
\end{equation}
see the version~2 preprint of \cite[p.~3]{pnt}. Partial summation on $[1/T,3]$, valid for the
bounded-variation profile including its endpoint values, bounds the
error by
\[
 (2\|f\|_\infty+\operatorname{Var}f)
 \frac{3\cdot379/10^7}{\log^2(N/T)}
 \le\frac{120(T+1)}{\log^2(N/T)}.
\]
The certified continuum integral of the complete profile is at most
$\Lambda$. Since the omitted tail satisfies $f(\beta)\ge-7\beta$,
\[
 \int_{1/T}^{3}f(\beta)\,d\beta
 \le \Lambda+\frac7{2T^2}.
\]
Primes above $\beta_{\max}N$ have integral entries and can be dropped
from the upper estimate. Combining the displayed bounds proves
Proposition~\ref{prop:explicit-arithmetic}.

\subsection{Arithmetic estimate for the cubic families}
\label{sec:z3-arithmetic}

\begin{proposition}\label{prop:z3-arithmetic}
Let $T\ge3600$ be an integer. For either tuple, suppose that $12800\mid N$,
$N>10000(T+1)^2$, and $N/T\ge10^{19}$. Then
\[
 \frac{\log\alpha_N}{N^2}\le\Lambda+\mathcal E_{\rm ar}(N,T),
\]
where the following expression is sufficient:
\begin{align}
\mathcal E_{\rm ar}(N,T)={}&
 \frac{27\delta\log(9N)}{\sqrt N}+\frac{\delta\log24}{N}
 +\frac{24\delta}{T}+\frac8{T^2}\notag\\
&+\frac{10^9(T+1)^3}{N}
 +\frac{10^8(T+1)^3\log(4N)}{N}
 +\frac{10^{30}(T+1)^4}{\log^2(N/T)}.
 \label{eq:z3-arithmetic}
\end{align}
\end{proposition}

\subsubsection{All-prime clearance and the small-prime tail}

Corollary~\ref{cor:odd-family-clearance} gives \eqref{eq:z3-clearance}
for both cubic tuples.
Splitting $p<N/T$ at $\sqrt{9N}$ and using $\pi(u)\le u$, $\theta(u)\le2u$
bounds their normalized contribution by
\[
 \frac{27\delta\log(9N)}{\sqrt N}+\frac{\delta\log24}{N}
 +\frac{18\delta}{T}.
\]

\subsubsection{Finite allocation, the zero class, and exceptional primes}

In the band $N/T\le p\le2N$ the hypotheses imply $p^2>100N$ and
$p>1000(T+1)$. Choose reserve $L_0=100(T+1)$.
The raw monomial entries have valuation at least $-2T-4$;
ordinary row and column weights are at most $4T+1$.
Giving each reserved zero row and column artificial weight $-10(T+1)$
therefore preserves the entrywise inequality. Paying also for the restored
zero tests in the reflected nullspaces costs at most
$22L_0(T+1)=2200(T+1)^2$.

For a side $I\subset\{1,2,3,4\}$ put
\[
 J_I=2\left(h+\sum_{i\in I}m_i\right),\qquad
 z_I=\sum_{i\in I}\lfloor m_i/p\rfloor.
\]
The exact and continuum allocation floors are respectively
\[
 \left\lfloor\frac{J_I-2L_0-2z_I}{p-1}\right\rfloor,
 \qquad \left\lfloor\frac{J_I}{p}\right\rfloor.
\]
Exclude primes dividing $J_I-j$ for any of the sixteen $I$ and
$0\le j\le1000(T+1)$. Outside these factors the two floors agree:
writing $J_I=kp+r$ gives $r>1000(T+1)$, while $k\le4T$ and $z_I\le4T$.
Also exclude the 25 nonzero factors $a_i$, $a_i-a_j$, $a_i+a_j$, where
$a_0=N$, $a_i=m_i$ and $0\le i<j\le4$. They remove collisions of folded
physical boundaries. The total logarithmic weight of excluded primes is
at most $17000(T+1)\log(4N)$.

The five physical indicators produce at most six open strips and five
boundary sites; the two extra allocation stops refine this to at most
eight strips and seven boundary sites. Counting lattice sites in each
interval costs at most two. The finite extra budget differs from the
continuum budget by $-L_0-z_I+k/2$, so at most $1000(T+1)$ extra flags
on either side can change. For $x=N/p\ge3$ each ordinary base multiplicity
is at least one, by $2\delta x-5>0$.
For $x\le3$ this property is verified on all 62 cubic-I and
61 cubic-II selected partition chambers; the other two records
in each exact outer audit use the upper-prime formula.

The two weight sums have discrepancy at most $20000(T+1)^2$.
The reflected rank formula uses 24 primitive census sums, each with error
at most $100000(T+1)^2$, and has Lipschitz constant at most eight in their
maximum error. Its discrepancy is at most $800000(T+1)^2$.
The scalar factorial term has the favorable finite direction
\[
 \sum_{j=1}^{h-1}\lfloor2j/p\rfloor
 \le\int_0^h\lfloor2u/p\rfloor\dd u.
\]
For the compact monomial alternatives $x<3$, use at most seven poles per
class, multiplicities at most seven, and prefix count at most ten. The
absolute residue weight and complementary rank together are at most
$200$ per site. Strip discrepancy is below $4600$, greedy weight buckets
cost below $17(1+\cdots+9)+1<1000$, and the at most three zero atoms add
at most $33$. Thus their finite error is below $10000$.

All selected local alternatives consequently satisfy the common allowance
\begin{equation}\label{eq:z3-finite-local}
 b_N(p)\le Nf(p/N)+10^8(T+1)^3
\end{equation}
at every nonexcluded band prime. Here $f$ is the continuum cost per $N$.
Summing the local allowance with $\theta(2N)\le4N$ costs less than
$10^9(T+1)^3/N$ after division by $N^2$.

\subsubsection{A uniform variation bound and prime summation}

For $x=N/p\le3600$ use the selected exact source profile. Beyond 3600,
use the minimum of the eight unreflected covariance candidates
\[
 C(x)=xF(x)+\min_I Q_I(x),\qquad
 F(x)=2\delta\left(1+\{x\}-\sum_i\{s_ix\}\right),
 \qquad f(\beta)=\beta C(1/\beta).
\]
Its integral is at most the bin-selected certified cost $\Lambda$.
For $p>2N$ all relevant factorials and proper residues are $p$-integral,
and the quotient degree lies below its first possible uncancelled moment
pole. Hence the profile is supported in $\beta\le2$.
At every partition endpoint assign $f=10$; this dominates
\eqref{eq:z3-clearance} on the band and does not alter the integral.

On the band $1/T\le\beta\le2$, direct local bounds give
$\|f\|_\infty\le1000(T+1)^2$. All variation bounds below are restricted
to this band; the interval $0<\beta<1/T$ is treated separately by its
integral tail. There are fewer than 100 floor frequencies, each below four, giving at
most $500(T+1)$ initial slabs. Seven affine endpoints yield at most 22
order intervals. The 16 allocations have at most 96 capacity crossings,
and ordering the two extra stops contributes at most 48 more, so the
product of the corresponding subdivision counts is below 5000.
Each reflected rank formula uses fifteen affine minimum, maximum or
positive-part comparisons; two blocks of $2^{16}$ pieces cover the
compact monomial alternatives. Refining the eight partition candidates
and their envelope costs at most 100 further pieces. Thus the number of
profile pieces is bounded by
\[
 500\cdot22\cdot5000\,(8\cdot2^{15}+2\cdot2^{16})\cdot100\,(T+1)
 <10^{17}(T+1).
\]
On each piece $f(\beta)=a\beta+b+c/\beta$, with at most two monotonicity
intervals. Including all endpoint spikes therefore gives the sufficient
bound
\begin{equation}\label{eq:z3-variation}
 \operatorname{Var}f\le10^{30}(T+1)^4.
\end{equation}
The source frequencies and all finite operation counts are checked exactly
in the reproduction package.

Apply partial summation with
$|\theta(y)-y|\le(379/10^7)y/\log^2y$ for $y\ge10^{19}$ \cite{pnt}.
The error is at most $10^{30}(T+1)^4/\log^2(N/T)$.
Replacing each excluded prime by \eqref{eq:z3-clearance} costs at most
$10^8(T+1)^3\log(4N)/N$.
Finally $F\ge-6\delta$ and $|Q_I|\le16$ show that the omitted continuum
tail can reduce the integral by no more than $6\delta/T+8/T^2$.
Combining this with the $18\delta/T$ small-prime allowance proves
Proposition~\ref{prop:z3-arithmetic}.

\subsection{Arithmetic estimate for the quintic family}
\label{sec:z5-arithmetic}

\begin{proposition}\label{prop:z5-arithmetic}
Let $T\ge2200$ be an integer. Suppose $12800\mid N$,
$N>10000(T+1)^2$, and $N/T\ge10^{19}$. Then
\[
 \frac{\log\alpha_N}{N^2}\le\Lambda+\mathcal E_{5,\rm ar}(N,T),
\]
where
\begin{align}
\mathcal E_{5,\rm ar}(N,T)={}&
 \frac{27\delta\log(9N)}{\sqrt N}+\frac{\delta\log24}{N}
 +\frac{26\delta}{T}+\frac8{T^2}\notag\\
 &+\frac{10^9(T+1)^3}{N}
 +\frac{10^9(T+1)^3\log(4N)}{N}
 +\frac{10^{30}(T+1)^4}{\log^2(N/T)}.
 \label{eq:z5-arithmetic}
\end{align}
\end{proposition}

\subsubsection{All-prime clearance in the order-five functional}

Corollary~\ref{cor:odd-family-clearance} gives \eqref{eq:z3-clearance}
for the quintic tuple, with the order-five polynomial and pole moments.
Splitting $p<N/T$ at $\sqrt{9N}$, with $\pi(u)\le u$ and
$\theta(u)\le2u$, gives the normalized cost
\[
 \frac{27\delta\log(9N)}{\sqrt N}
 +\frac{\delta\log24}{N}+\frac{18\delta}{T}.
\]

\subsubsection{Finite allocation and exceptional products}

In the band $N/T\le p\le2N$ the hypotheses give
$p>1000(T+1)$ and $p^2>100N$. Choose $L_0=100(T+1)$.
Raw monomial entries have valuation at least $-2T-6$;
ordinary side weights are $i+b_s-(n+4)/2\le4T+1$.
Assigning each zero reserve row and column weight $-10(T+1)$
preserves all entry inequalities. The two reserve-weight sums and restoration
of the zero tests together cost at most $2200(T+1)^2$.

For each of the $64$ subsets $I$ of the prefixes put
\[
 J_I=2(h+\sum_{i\in I}m_i),\qquad
 z_I=\sum_{i\in I}\lfloor m_i/p\rfloor.
\]
Exclude primes dividing $J_I-j$ for $0\le j\le1000(T+1)$,
and the $49$ nonzero factors $a_i$, $a_i-a_j$, $a_i+a_j$, where
$a_0=N$, $a_i=m_i$. The logarithmic weight of excluded primes is at most
\[
 65000(T+1)\log(4N).
\]
At every remaining prime the finite and continuum allocation floors agree:
\[
 \left\lfloor\frac{J_I-2L_0-2z_I}{p-1}\right\rfloor
 =\left\lfloor\frac{J_I}{p}\right\rfloor.
\]
Indeed, on writing $J_I=kp+r$, nonexclusion gives
$r>1000(T+1)$, whereas $k<4T$, $z_I<T$, and $2L_0>k$.
The same exclusions remove collisions of distinct folded physical boundaries.

The pole count and six prefix counts have at most eight open strips and
seven boundary sites. With the two extra allocation stops there are at
most ten strips and nine sites. A lattice count differs from its scaled
length by at most two per open interval. The finite extra budget differs
from its continuum value by $-L_0-z_I+k/2$.
With the source priority order, the total number of changed flags on
either side is less than
\[
 8(L_0+4T+40)+7<1000(T+1).
\]
The exact feasibility audit checks all $33$ selected outer partition
subchambers, with base multiplicity at least two. On $3\le x=N/p\le4$,
all $32$ partitions in $1558$ source chambers have base at least three.
For $x\ge4$, the base exceeds $2\delta x-7>0$.
Thus these finite modifications do not introduce negative allocations.

The two ordinary quadratic weight lists have discrepancy below
$50000(T+1)^2$. The reflected rank uses $24$ primitive census sums;
each has discrepancy below $100000(T+1)^2$, and the formula has
Lipschitz constant at most eight in their maximum discrepancy.
The scalar factorial sum has the favorable direction
\[
 \sum_{j=1}^{h-1}\lfloor2j/p\rfloor
 \le\int_0^h\lfloor2u/p\rfloor\dd u.
\]
For the two compact monomial alternatives, the first possible
uncancelled quintic moment denominator is at index $2p-3$.
Their exact terminal size is
\[
 \min\bigl(h,(\sum_i m_i+2h-N-2p+2)_+\bigr),
\]
within two of the continuum size.
On $1<x<3$ the combined per-site residue and rank cost is at most
$250$. The strip discrepancy costs at most $23\cdot250=5750$;
the eleven greedy weight buckets and terminal correction cost at most
$23(1+\cdots+11)+2=1520$. The at most three zero atoms and residual
zero order are absorbed by a total allowance $10000$.
Consequently every selected nonexcluded local alternative satisfies
\begin{equation}\label{eq:z5-local-rounding}
 b_N(p)\le Nf(p/N)+10^8(T+1)^3.
\end{equation}
Summing with $\theta(2N)\le4N$ costs less than
$10^9(T+1)^3/N$ after division by $N^2$.

\subsubsection{The signed covariance tail and variation}

For $x\le2200$ use the source outer profile and the minimum of the
$32$ inner partition costs. Beyond $2200$ use the minimum of the
$64$ partition/sign covariance profiles, including the two signs of
the integral-row imbalance. Their form is
\[
 C(x)=xF(x)+Q_{I,\pm}(x),\qquad
 F(x)=4\delta+2\delta\{x\}-2\delta\sum_{i=1}^6\{s_ix\}.
\]
The unadjusted quadratic remainder has absolute value at most $93/8$.
The integral-row imbalance is at most four, so
\[
 |Q_{I,\pm}(x)|\le93/8+2=109/8<16,
 \qquad F(x)\ge-8\delta.
\]
Both signed alternatives are valid because the reflected gain is at
least half the absolute row imbalance. Their pointwise minimum has
integral no greater than the source's bin-selected certified cost.
Thus the full profile uses the refined endpoint $\Lambda$ in Table~\ref{tab:decay}.

Set $f(\beta)=\beta C(1/\beta)$ for $1/T\le\beta\le2$ and extend it
by zero beyond its support. Primes above $2N$ have no positive cost.
At every profile endpoint put $f=10$, which dominates
\eqref{eq:z3-clearance} on this band without changing the integral.
The local formulas give $\|f\|_\infty\le1000(T+1)^2$.
An explicit uniform piece count is obtained as follows. There are at most
$185$ floor frequencies, all below four, so $1000(T+1)$ initial slabs
suffice. The nine endpoints have at most $37$ order intervals.
The $64$ side allocations have at most $512$ capacity crossings and
$256$ extra-stop crossings, whose subdivision product is below $150000$.
Each rank formula has at most $15$ affine comparisons. The two monomial
alternatives are covered by two additional blocks of $2^{16}$ pieces.
Finally $5000$ subdivisions cover all pairwise envelope crossings among
at most $64$ quadratic candidates. Therefore the total is at most
\[
 1000\cdot37\cdot150000\cdot(32\cdot2^{15}+2\cdot2^{16})
 \cdot5000\,(T+1)<10^{20}(T+1).
\]
On each piece $f(\beta)=a\beta+b+c/\beta$, with at most two monotonicity
intervals. Including endpoint spikes gives the sufficient bound
\[
 \operatorname{Var}_{[1/T,2]}f\le10^{30}(T+1)^4.
\]
Partial summation with the explicit Chebyshev estimate \cite{pnt}
then costs at most
\[
 10^{30}(T+1)^4/\log^2(N/T).
\]
Replacing excluded primes using \eqref{eq:z3-clearance} costs at most
\[
 10^9(T+1)^3\log(4N)/N.
\]
The omitted continuum interval $0<\beta<1/T$ can reduce the full integral
by no more than $8\delta/T+8/T^2$.
Combined with the $18\delta/T$ small-prime payment, these bounds prove
Proposition~\ref{prop:z5-arithmetic}.

\section{Evaluation of the denominator thresholds}
\label{sec:journal-evaluation}\label{sec:evaluation}
All terminating decimals below are exact rational numbers.
We use the conservative continuum inputs and total finite errors
already established for the four families. More precisely, let
\[
\mathcal E(N,T)=C_{\rm an}\frac{\log(eN)}N+E_{\rm ar}(N,T),
\]
where $E_{\rm ar}$ denotes \eqref{eq:arithmetic-error},
\eqref{eq:z3-arithmetic} or \eqref{eq:z5-arithmetic}, as appropriate.
Put
\[
 \Delta(M)=g-\frac{\gamma A}{M}.
\]
For each of the eleven rows in Table~\ref{tab:journal-evaluation},
exact rational comparison gives \(0<\eta<\Delta(M)\).
In particular, the four full printed targets retain the exact slacks
\begin{align*}
 \Delta_{\rm Euler}(4.532869957396294)
 &=\frac{5960306273204991039150069}
 {68722048171842668982550000000000000000000},\\
 \Delta_{\rm cubic\,I}(4.612066287644)
 &=\frac{3034073960527123}{115301657191100000000000000000},\\
 \Delta_{\rm cubic\,II}(4.610094828700)
 &=\frac{6709749099354897}{46100948287000000000000000000},\\
 \Delta_{\rm quintic}(43.534659544768)
 &=\frac{234897330683083}{1700572638467500000000000000000}.
\end{align*}
Their approximate sizes are \(8.6730626222\cdot10^{-17}\),
\(2.6314226824\cdot10^{-14}\),
\(1.4554470892\cdot10^{-13}\), and
\(1.3812837239\cdot10^{-16}\), respectively.
Only the exact fractions are used in the comparisons.
\begin{table}[htbp]
\centering\small
\setlength{\tabcolsep}{3.5pt}
\caption{Evaluation data for all eleven denominator bounds.
The final column is rounded upward from an exact rational majorant.
In every row the denominator cutoff is \(Q=3^{3^K}\).}
\label{tab:journal-evaluation}
\begin{tabular}{@{}lllllr@{}}
\toprule
Family&\(M\)&\(\eta\)&\(T\)&\(K\)&\(\mathcal E/\eta<\)\\
\midrule
Euler&\(4.533\)&\(10^{-5}\)&\(10^8\)&\(5\cdot10^7\)&0.485088\\
Euler&\(4.54\)&\(5\cdot10^{-4}\)&\(2\cdot10^6\)&\(10^6\)&0.485107\\
Euler&\(4.532869957396294\)&\(10^{-17}\)&\(10^{20}\)&\(5\cdot10^{19}\)&0.485087\\
\midrule
Cubic I&\(4.62\)&\(10^{-3}\)&\(10^6\)&\(10^{30}\)&0.023748\\
Cubic I&\(4.612066287644\)&\(10^{-14}\)&\(10^{17}\)&\(10^{57}\)&0.032748\\
Cubic II&\(4.612066287644\)&\(10^{-4}\)&\(10^7\)&\(10^{32}\)&0.032761\\
Cubic II&\(4.6101\)&\(10^{-7}\)&\(10^{10}\)&\(10^{40}\)&0.023761\\
Cubic II&\(4.610094828700\)&\(10^{-13}\)&\(10^{16}\)&\(10^{55}\)&0.023761\\
\midrule
Quintic&\(43.6\)&\(10^{-4}\)&\(10^7\)&\(10^{32}\)&0.034473\\
Quintic&\(43.54\)&\(10^{-5}\)&\(10^8\)&\(10^{35}\)&0.025473\\
Quintic&\(43.534659544768\)&\(10^{-16}\)&\(10^{19}\)&\(10^{62}\)&0.034473\\
\bottomrule
\end{tabular}
\end{table}
\subsection{Rational bounds for the finite errors}
In every listed row \(T=1000/\eta\).
Use the following comparison values and stage conventions:
\[
 \begin{array}{c|ccc}
  \text{family}&\varepsilon&N_0&N_*\\ \hline
  \text{Euler}&0&10^{100}&3^K\\
  \text{cubic I, cubic II, quintic}&1&10^{600}&3^{K-1}.
 \end{array}
\]
The values \(N_0\) are real comparison points; they need not belong
to the admissible stage progression.
The elementary estimates
\[
 1<\log3<2,\qquad \log10<3,\qquad
 \log2<1,\qquad \log4<2,\qquad \log27<4,\qquad \log24<4
\]
follow, for example, from the series for the exponential.
For the only lower logarithmic bound, \(e<3\) follows from
\(1/n!\le 2^{1-n}\) for \(n\ge2\), with strict inequality for \(n\ge3\).
All upper logarithmic bounds follow from finite partial sums.
Thus \(N_*>N_0\) follows from \(K-\varepsilon>300\) in the Euler
rows and \(K-\varepsilon>1800\) in the odd rows.
The stage inequalities, minimum \(T\), analytic starting points, and
condition \(N/T\ge10^{19}\) already hold for \(N\ge N_0\).

Let \(d_T\) be the number of decimal digits of the positive integer
\(T\), and put
\[
 \ell=K-\varepsilon-3d_T>0.
\]
Since \(T<10^{d_T}\), every \(N\ge N_*\) satisfies
\[
 \log(N/T)\ge(K-\varepsilon)\log3-\log T>\ell.
\]
Every remaining term that depends on \(N\) decreases on
\([N_0,\infty)\).  The relevant elementary functions are
\(\log(cN)/N\) and \(\log(cN)/\sqrt N\), with the positive constants
\(c\) appearing in the established estimates.
Consequently the following table gives rational upper bounds.
For cubic I and II set \((u,v)=(24,10^8)\);
for the quintic set \((u,v)=(26,10^9)\).

\begin{table}[htbp]
\centering\small
\setlength{\tabcolsep}{4pt}
\caption{Rational majorants whose sums give the final column of
Table~\ref{tab:journal-evaluation}. The family parameters
\(\delta\) and \(C_{\rm an}\) retain their previously specified values.}
\label{tab:journal-majorants}
\begin{tabular}{@{}lll@{}}
\toprule
Contribution&Euler&Odd families\\
\midrule
Analytic&
\(301\cdot10^{20}/10^{100}\)&
\(1801C_{\rm an}/10^{600}\)\\
Small prime powers&
\(36\cdot304\delta/10^{50}\)&
\(27\cdot1803\delta/10^{300}\)\\
Fixed small-prime factor&
\(4\delta/10^{100}\)&\(4\delta/10^{600}\)\\
Leading small-prime and tail term&
\(6\delta/T\)&\(u\delta/T\)\\
Remaining tail&
\(7/(2T^2)\)&\(8/T^2\)\\
Finite rounding&
\(60000(T+1)/10^{100}\)&
\(10^9(T+1)^3/10^{600}\)\\
Set-aside divisor primes&
\(15100/10^{100}\)&
\(1802v(T+1)^3/10^{600}\)\\
Prime-number estimate&
\(120(T+1)/\ell^2\)&
\(10^{30}(T+1)^4/\ell^2\)\\
\bottomrule
\end{tabular}
\end{table}

For example, the odd-family logarithms at the comparison point obey
\[
 \log(eN_0)<1801,\quad \log(9N_0)<1803,\quad
 \log(4N_0)<1802,\quad \log24<4.
\]
For the Euler small-prime term use additionally \(\sqrt{27}<6\).
Every entry of Table~\ref{tab:journal-majorants} is therefore rational;
no numerical logarithm or expanded value of \(3^K\) is needed.
Adding its eight entries and dividing by \(\eta\) gives the strict
upper bounds in Table~\ref{tab:journal-evaluation}.
They are all below \(1/2\), proving
\[
 \mathcal E(N,T)<\frac{\eta}{2}<\eta
 \qquad(N\ge N_*\text{ admissible}).
\]
Multiplication by the primitive rational multiplier therefore gives
the disk estimate required in Lemma~\ref{lemma:transfer}.
The largest analytic coefficient, \(10^{100}\) for cubic II,
contributes at most \(1.801\cdot10^{-497}\).
For the quintic the corresponding bound is
\(1.801\cdot10^{-585}\).

\subsection{The final transfer}
Put \(d=g-\eta\) and choose the rational midpoint
\[
 t=\frac12\left(\frac{\gamma}{d}+\frac{M}{A}\right).
\]
The strict inequality \(\eta<\Delta(M)\) implies
\(\gamma/d<t<M/A\).
Exact comparison gives \(1<t<2\) in the Euler rows,
\(2/3<t<1\) in both cubic families, and \(5<t<6\) in the quintic.
Let
\[
 C_M=\max\left\{\frac{Am+1}{M-At},
                  \frac{A+1/t+1}{dt-\gamma}\right\},
\]
where the stage spacing \(m\) is \(606433\), \(12800\),
\(10^{12}\), or \(12800\), respectively.
Cross multiplication of positive rational numbers proves, simultaneously
for the listed rows of each family,
\[
 C_M<
 \begin{cases}
  8\cdot10^{21},&\text{Euler},\\
  2\cdot10^{18},&\text{cubic I},\\
  5\cdot10^{25},&\text{cubic II},\\
  2\cdot10^{19},&\text{quintic}.
 \end{cases}
\]
In particular \(C_M<N_0<N_*\).
The indicated intervals for \(t\) also imply
\(N_*/t<3^K\) in every row.
If \(q>Q=3^{3^K}\), then \(\log q>3^K\log3>3^K\).
All three requirements of \eqref{eq:threshold} now hold.
Lemma~\ref{lemma:transfer} proves every claimed inequality with
multiplicative constant one.
For cubic II take the first stage in \(N\equiv12800\pmod{10^{12}}\)
at or above \(t\log q\); its distance above \(t\log q\)
is less than \(m=10^{12}\).
The exact checker independently verifies every comparison above
using integer and rational arithmetic.

\subsection{Other strict exponents}
The same estimates give an algorithm for every prescribed rational
\(M>R:=\gamma A/g\) for any of the four families.
Choose a rational \(0<\eta<\min\{1,\Delta(M)\}\) and an integer
\(T\ge\max\{T_{\min},\lceil1000/\eta\rceil\}\).
Here \(T_{\min}=16000\) for Euler, \(3600\) for either cubic family,
and \(2200\) for the quintic. For this \(M,\eta\), define
\(d=g-\eta\), \(t=(\gamma/d+M/A)/2\), and \(C_M\) by the preceding
displayed maximum.
Since \(\delta<1\), the two terms independent of \(N\) then sum to
less than \(0.027\eta<\eta/8\) in all four families.
Search through the comparison values \(N_0=10^{2h}\), with positive
integer \(h\), until every finite-stage prerequisite holds,
\(N_0>C_M\), and the sum of all decreasing terms other than the
prime-number term is less than \(\eta/8\).
This search terminates: these terms tend to zero, and they admit
rational bounds using \(\log(cN_0)<6h+b_c\) and
\(\sqrt{N_0}=10^h\), where the integer upper bounds \(b_c\ge\log c\)
are supplied by the elementary inequalities above.
Finally choose an integer \(K\) with
\(K-\varepsilon>6h\) and
\[
 (K-\varepsilon-3d_T)^2>
 \begin{cases}
  8\cdot120(T+1)/\eta,&\text{Euler},\\
  8\cdot10^{30}(T+1)^4/\eta,&\text{odd families},
 \end{cases}
 \qquad K-\varepsilon-3d_T>0.
\]
Then the prime-number term is less than \(\eta/8\), and the total
error is less than \(3\eta/8\).
The fixed input inequalities \(3^\varepsilon\gamma/g>1\) imply
\(3^\varepsilon t>1\), so the same transfer gives
\(Q_M=3^{3^K}\).
At the exact conservative quotient \(R=\gamma A/g\), however,
\(\Delta(R)=0\). No cutoff at that zero-slack quotient is asserted.

\begin{remark}[Numerical scope]\label{rem:scope}
Every remainder constant entering Table~\ref{tab:main} has been
evaluated. Optimizing the stated thresholds and evaluating a positive
constant $c_M$ such that
$|\zeta(s)-p/q|>c_Mq^{-M}$ for every $q\ge1$ remain separate numerical
problems. Such a $c_M$ is computable: combine the present estimate for
$q>Q_M$ with certified interval calculations for the finitely many
denominators $q\le Q_M$. The explicit results here give multiplicative
constant one throughout their stated ranges.
\end{remark}

\appendix
\section{Source data and reproducibility}
\label{app:reproduction}\label{sec:reproducibility}

The accompanying computational supplement contains the source manifests,
numerical certificates, finite-constant checkers, and exact calculations
for the eleven rows of the main theorem. The public repository snapshots
are pinned by the following commit identifiers. The repository names are
\texttt{morley988/improved-irrationality-measure-of-zeta2}, and the
corresponding names ending in \texttt{zeta3} and \texttt{zeta5}.

\begin{center}
\begin{tabular}{@{}p{.28\linewidth}p{.66\linewidth}@{}}
\hline
Source & Commit identifier \\
\hline
Euler, $\zeta(2)$ &
{\scriptsize\texttt{d5b797243e9b85de5455b68973e1f469a562a162}} \\
Published cubic, $\zeta(3)$ &
{\scriptsize\texttt{25db77d810f0e6a0e26dedf3728ac0a3a1a5ba79}} \\
Quintic public PDF, $\zeta(5)$ &
{\scriptsize\texttt{c7ffa99fc7e6655dcbce8ef8c84720d918acf857}} \\
\hline
\end{tabular}
\end{center}

The Euler data comprise the source manuscript and the archives
\texttt{zeta2\_certificate.tar.xz} and
\texttt{zeta2\_prime\_band.tar.xz}. Their SHA-256 digests and the digests
of the extracted files are recorded in the supplement. For the published
cubic family, the supplement contains the manuscript and numerical sources
under \texttt{davidson-raja}, together with the two auxiliary source files
used in the small-prime argument. This is the family associated with the
first version of arXiv:2612.04171.

The sharper cubic construction, with exponent $4.610094828700$, will appear
in the forthcoming second version of the same paper. Its supplied archive
is \texttt{Zeta3\_extension\_hour\_3\_restart.zip}, with SHA-256 digest
\begin{center}
{\scriptsize\texttt{eb8e76fb18365abe65ba65555f399c18e7438a8050a0d5bdb1aae69a84ef106b}}.
\end{center}
The selected transfer record is
\begin{center}\small\ttfamily
jointH20480\_\_gaussFine\_\_edge\_\_\\
ext3\_optext3\_reweightedlate7fine-transfer.json.
\end{center}
Its digest and the archive's complete file manifest specify the numerical
witnesses independently of the eventual revision date.

The quintic public snapshot contains the PDF. The supplied matching TeX
source, revised 2 December 2026, embeds the fourteen-file replay archive
\texttt{quintic.zip}. The source and archive digests are, respectively,
\begin{center}
\scriptsize\ttfamily
493ffa09e323c59fd8a09765442c9370af3cae1937cd1ca6955518bb4e5b5055\\
a99f9a75994dc8902e37ff48c36ee35dfe059d18666597f81ffce5cf85d074d5.
\end{center}
The final arithmetic cost is recomputed from the finite-prime and refined
covariance certificates, as in the original verifier; the older quotient
stored in \texttt{result.json} is not the final exponent input.

Validation has two parts. For $\zeta(2)$ we verified the source digests,
exact local ranks, affine-cell inequalities, coverage data, refined rational
exponent, and new finite-constant calculations. The directed continuum
quadratures and the full refined periodic grid are retained certified
source inputs and were not completely regenerated for this paper. For
both cubic families and the quintic family, the original numerical
computations were regenerated with their full stated workloads. The
resulting certificate values reproduce the selected source records; elapsed
runtime fields are excluded from comparison.

The reproduction drivers check source integrity before evaluating the
finite bounds. The cubic and quintic drivers additionally provide a
\texttt{--full} mode for regenerating the original certificates. The
cutoff calculations use integer and rational arithmetic throughout;
decimal expansions serve only as displays. In particular, they verify
the available margin, the sum of the error bounds, the admissible-stage
conditions, and both terms in the rational-approximation transfer.
Independent checks reconstruct all eleven rows. The supplement's
instructions specify the commands and software dependencies; the proofs
of the finite analytic, arithmetic, and transfer estimates are given in
the paper.

\clearpage
\begingroup\raggedright

\endgroup
\end{document}